\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks,pdfstartview={}]{hyperref}
\usepackage{url}
\usepackage{graphicx}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{thmone}{Theorem 1}
\newtheorem*{thmtwo}{Theorem 2}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\CF}{\mathcal{C}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Ip}{I.}                      
\newcommand{\IIp}{II.}                    

\title[The limit map of perpendicular beams III]{The limit map of perpendicular beams in right triangles III: one
continued-fraction rule for the staying finite points on the bottom strip of every scale}
\author{Joshua Boorstein}
\email{josh.boorstein@outlook.com}
\urladdr{https://orcid.org/0009-0007-1291-2321}

\begin{document}

\begin{abstract}
In a right triangle whose acute angle $\alpha$ tends to $0$ inside a continued-fraction panel, the perpendicular billiard
trajectories from a leg have a limit: a reversible piecewise translation $T_G$ of $\Z \times \R$, where $G \in (0, 1)$ is the
position of $\alpha$ in its panel. Its finite points, the parameters at which the leg is covered, up to finitely many
launches, by finitely many intervals of launches whose orbits close up with a common itinerary, are the limit picture of finite
beam partitions at irrational angles. The parameter line splits into scales $K = -1, 0, 1, \dots$, and on the bottom strip of
each scale we classify the finite points whose orbits stay at that scale: they are those with $1/(2G) = [(K+2)(K+3) - 1; a_1,
\dots, a_n]$, $n$ odd, $a_1$ odd and $a_2, \dots, a_n$ even, the same rule at every scale, because on the bottom strip the test is
made in the lowest room. At these points we list the cells: there are $K + \frac12(3 + a_1 + a_3 + \dots + a_n)$ of them,
one of which carries the whole kink, and every closing hit is explicit and less than $q$, where $G = r/q$. Finite points whose orbits leave the scale also occur on these strips; they are not classified here. On
scale $-1$ the finite points whose cells are in range, a condition weaker than staying, are classified by a rule modulo $4$ on
alternate continued-fraction digits, through a renormalization of $T_G$ along a two-step Gauss orbit. The proofs read $T_G$ as a stack of Aaronson--Keane walks of rotations, as set up in a companion
paper, renormalized by rules that follow from Ralston's renormalization.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $T$ be a right triangle with right-angle vertex $R$ and acute angle $\alpha$ at the vertex $O$, and let $L_1 = RA$ be
the leg opposite $O$. A billiard trajectory leaving $L_1$ perpendicularly is periodic for almost every starting point
\cite{CHK}, and the periodic ones come in open strips, the \emph{beams} of $L_1$. Write the angle in continued-fraction
coordinates, $x := 2\alpha/\pi = 1/(m + G)$ with $m = \lfloor 1/x \rfloor$ and $G \in [0, 1)$, and let $m \to \infty$ with $G$
fixed. The perpendicular billiard has a limit \cite{FPC}, the map $T_G$ of $\Z \times \R$ given by
\[ T_G(\mu, y) = (\mu', y'), \qquad \mu' = \mu + \sgn y, \quad y' = 2\langle y - \mu'G\rangle - y, \]
where $\langle z \rangle := z - \lfloor z + \frac12 \rfloor$. A \emph{launch} is a point $(0, s/2)$, $s \in (0, 1)$, of the
\emph{leg}, and the orbit \emph{folds} when it reaches the set $\{T_G(\mu, y) = (-\mu - \sgn y, y)\}$, the limit of the
perpendicular hit that closes a beam. A \emph{cell} is a maximal interval of launches that reach the fold with the same
itinerary, and $G$ is a \emph{finite point} if finitely many cells cover the leg up to finitely many points. By \cite{FPC} the
finite points of $T_G$ are the limit picture of finite beam partitions at irrational angles.

We use the definitions and results of the companion papers \cite{TGI} and \cite{TGII}, and cite them as \emph{Lemma~\Ip x},
\emph{Lemma~\IIp x}, and so on; Section~\ref{sec:fromI} recalls what we use. There every finite point is shown to be a rational $r/q$ with $4 \mid q$ below $\frac12$, with gaps that open in
alternating directions as $G$ moves off it (\cite[Theorem~1]{TGI}); in \cite{TGII} $T_G$ is shown to be made of \emph{rooms}: for $j \in \Z$ the
levels $j$ and $j + 1$ form room $j$, which, when $G_j := (2j + 1)G < \frac12$, carries the Aaronson--Keane walk \cite{AK} of the
rotation by $\theta_j := \{1/(2G_j)\}$, and below a fixed level an orbit follows one walk $u \mapsto 1 - \Phi(u)$ built from these
(\cite[Theorem~1]{TGII}). This paper uses the rooms to classify finite points. Here the map is a stack of walks, and its parameter line
is made of \emph{scales}; on the bottom strip of each, the finite points that stay in their scale follow one continued-fraction
rule.

\subsection*{Every scale}
Write $\xi := 1/(2G)$. For an integer $K \ge -1$ the \emph{scale} $K$ is the set of $G$ with $(K+1)(K+2) < \xi < (K+2)(K+3)$.
Put $c_K := (K+2)(K+3) - 1$; the \emph{bottom strip} of scale $K$ is $c_K < \xi < c_K + 1$, and for $K \ge 0$ its \emph{middle
strip} is $(K+2)^2 \le \xi \le c_K$. So scale $-1$ is $\frac14 < G < 1$, with bottom strip $(\frac14, \frac12)$; scale $0$ is
$(\frac1{12}, \frac14)$, with bottom strip $(\frac1{12}, \frac1{10})$, middle strip $[\frac1{10}, \frac18]$ and the rest, $(\frac18,
\frac14)$, its upper strip. A cell \emph{stays at scale $K$} if $|\mu_\nu| \le K + 2$ along it: its orbit uses only the rooms $0,
\dots, K + 1$. It \emph{stays} if it stays at scale $-1$, i.e.\ never leaves the \emph{first pair} of levels $|\mu| \le 1$, and it
\emph{climbs} if its orbit leaves the first pair. It is \emph{in range} if none of its steps has a positive offset $\delta$
(Definition~I.2.3; in the billiard, no step is longer than $m$ sides). As $G$ moves, each end of a cell follows a
constraint line tight there; the \emph{kink} of a cell is the spread of the slopes of these lines, and the cell is \emph{kinked} if
its kink is positive (Section~\ref{sec:fromI}). 

\begin{thmone}
Let $K \ge -1$.
\begin{enumerate}
\item A point $G$ of the bottom strip of scale $K$ is a finite point of $T_G$ all of whose cells stay at scale $K$ if and only if
\begin{equation}\label{eq:rule}
\xi = [c_K; a_1, \dots, a_n], \qquad n \text{ odd},\quad a_1 \text{ odd},\quad a_2, \dots, a_n \text{ even},
\end{equation}
in the expansion whose last digit is at least $2$.
\item For $K \ge 0$ no point of the middle strip of scale $K$ is a finite point of $T_G$.
\item At every point of \eqref{eq:rule} the leg has exactly $K + \frac12(3 + a_1 + a_3 + \dots + a_n)$ cells, with positions and
closing times given by the convergents of $\xi$ \textup{(}Corollary~\ref{cor:classcount}\textup{)}, and exactly one of them is kinked: the lowest cell above $s_K = 2(K+1)(K+2)G$ \textup{(}the bottom cell if $K = -1$\textup{)}, with kink $q/2$, where $q$
is the denominator of $G$ \textup{(}Figure~\ref{fig:classpoint}\textup{)}.
\end{enumerate}
\end{thmone}

\emph{What Theorem~1 covers.} Staying at scale $K$ is the reach of the room normal form (\cite[Theorem~1(iii)]{TGII}), not a billiard
condition. For $K \ge 0$ it is strictly stronger than being in range: the census finds finite points one room up, in range but
with cells that climb past level $K + 2$, on the bottom strips of the scales $0$, $1$, $2$ (counted in Section~\ref{sec:rest}), and
these are not classified here (Section~\ref{sec:rest}, Problem~1 of Section~\ref{sec:open}). On scale $-1$ the two notions agree:
by Theorem~2 and Remark~\ref{rem:cwcf} the in-range finite points of $(\frac14, \frac12)$ are exactly those of \eqref{eq:rule}, and the census
also finds finite points there that are not in range (Table~\ref{tab:coverage}).

So the rule \eqref{eq:rule} reads only $\xi - c_K$, and is the same in every scale (Figure~\ref{fig:scales}); only the number of
cells grows with the scale, by one rung per scale. Part (iii) says that the class \eqref{eq:rule} is the simplest case of
\cite[Theorem~1]{TGI}, total kink $q/2$ (the odd integer $\chi$ there is $1$) carried by a single kinked cell; it is what the lift
of \cite{FPC} glues at. By \cite[Thm.~1]{FPC} every point of \eqref{eq:rule} is non-degenerate and lifts to irrational angles
with finitely many beams in all large panels (the paragraph after Corollary~\ref{cor:classcount}, where non-degeneracy is
recalled). 
What it does not give is the finite points one room up, which are in range and so are candidates for the lift as well; they are
not classified here. For readers of the Aaronson--Keane walk, Theorem~1(i) is a window test on the first-return partition at a
rational rotation number, decided by Ralston's rules.
Part (i) is Theorem~\ref{thm:WCFK}, (ii) Theorem~\ref{thm:empty}(i) and (iii) Corollaries~\ref{cor:classk1} and~\ref{cor:classcount}.
The proof of (i) is a window test: on the bottom strip a launch enters only room $0$, is reflected in its own cell of the
first-return partition $A(\theta_0)$ of the Aaronson--Keane walk, $\theta_0 = \xi - c_K$, and folds if the image stays in the
window $[0, 1 - \theta_0]$; Ralston's rules (\cite[Lemma~2.1]{AK26}, after \cite[\S3]{Ral}) turn the question whether the window's edge falls between two cells into the digit
parities of \eqref{eq:rule}.
So Theorem~1(i) is a statement about one partition, $A(\theta_0)$, and its window; the scale enters only through $c_K$ and the
$K + 1$ rungs below room $0$, which every launch passes straight through. In the coordinate $y = |1 - 2\theta|$ Ralston's rules
are the even continued fraction map \cite{KL96, BS21}, the subject of \cite{TGV}, and \eqref{eq:rule} is a condition on the
even continued fraction of $|1 - 2\theta_0|$: it holds exactly when $\theta_0$ has odd numerator and denominator and the digits
of $|1 - 2\theta_0|$ are all $2$ until the expansion reaches $\frac13$, i.e.\ when $|1 - 2\theta_0|$ is reached from $\frac13$
by the maps $y \mapsto 1/(2 \pm y)$ (\cite[Proposition~4.5]{AK26}; no proof here uses it).

\begin{figure}[htbp]
\centering
\includegraphics[width=0.9\textwidth]{fig0.pdf}
\caption{Theorem~1 on the parameter line, one row for each scale $K = -1, \dots, 3$, with $G$ increasing to the right. Each row
is drawn piecewise linearly in $\xi = 1/(2G)$, on two scales: the bottom strip $(c_K, c_K + 1)$ fills the left $48\%$ of every row,
and the rest of the scale, $2K + 3$ units of $\xi$, the other $52\%$, so for $K \ge 0$ the bottom strip is drawn at about
$2K + 3$ times the scale of the rest (eight times at $K = 3$); at $K = -1$ the rest is $\frac12 \le \xi \le 1$, drawn at about twice
the scale of the bottom strip. The labels under the
rows are values of $G$. Ticks: the points of the rule \eqref{eq:rule} at
which $\xi - c_K$ has denominator at most $70$ (tall, medium, short: $n = 1, 3, 5$); they are the same in every row, since the
rule reads only $\xi - c_K$. Grey: no finite point: the middle strips (Theorem~1(ii)), and the top of the upper strip, $(K + 1)(K + 3) < \xi < (K + 2)^2$,
for $K = 0, 2, 3$ (\cite[Cor.~1]{TGV}; at $K = 0$ this is $(\frac18, \frac16)$, for staying points Theorem~\ref{thm:empty}(ii)). Hatched: no finite point at all ($G > \frac12$, \cite[Theorem~1]{TGI}). White: not classified
here. Purple marks above the rows: the finite points found by the census outside the theorems, counted in
Table~\ref{tab:coverage} and Section~\ref{sec:rest}: with denominator at most $128$, those of $(\frac14, \frac12)$ that are not in
range, of the door $(\frac16, \frac14)$ and of the upper strips (one, at $K = 5$, is off the figure); with denominator at most
$300$, $400$, $500$, those one room up on the bottom strips of $K = 0, 1, 2$. Circles: the points $\xi = [1; 2j - 1]$, $j = 2, \dots, 8$; triangles: the corners
$\xi = J(J + 1)$ between consecutive scales. These are the limits of the two explicit families of finite partitions of
\cite[Thm.~A]{FPA}: the circles are points of \eqref{eq:rule} with $j$ cells (Theorem~1(iii)), the triangles finite points of
$T_G$ with $J$ cells (Proposition~\ref{prop:corners}).}
\label{fig:scales}
\end{figure}

\subsection*{\texorpdfstring{Scale $-1$ by renormalization}{Scale -1 by renormalization}}
On $(\frac14, \frac12)$ there is a second description of the class, in the variable $\vartheta := 4(\frac12 - G) \in (0, 1)$,
proved through a renormalization. Write $\vartheta = [0; c_1, c_2 + \vartheta'']$, $0 \le \vartheta'' < 1$, and let $G'' :=
\frac12 - \vartheta''/4$ be the point two Gauss steps further on.

\begin{thmtwo}
Let $\frac14 < G < \frac12$. Then $G$ is a finite point all of whose cells are in range if and only if
\[ \vartheta \in \CF := \bigl\{ [0; c_1, \dots, c_{2n}] :\ n \ge 1,\ c_{2i} \equiv 0 \ (i < n),\ c_{2n} \equiv 1 \pmod 4 \bigr\}, \]
and then the leg has exactly $c_1 + c_3 + \dots + c_{2n-1} + 1$ cells, all staying at scale $-1$.
\end{thmtwo}

Being in range is weaker than staying, so Theorem~2 says that on $(\frac14, \frac12)$ the weaker and
natural condition already forces the cells to stay. In range is the billiard's own condition: by \cite{FPC} the in-range cells
are those realised in large panels by steps of at most $m$ sides, and the lift of \cite{FPC} is stated for in-range finite
points. By Remark~\ref{rem:cwcf}, $\vartheta \in \CF$ is the rule \eqref{eq:rule} at $K
= -1$ in other digits, so Theorem~2 also re-proves Theorem~1(i) there. Theorem~2 is Lemma~\ref{thm:class} and
Theorem~\ref{thm:C}. The proof runs through a renormalization (Proposition~\ref{prop:renorm}): the top of the leg, $(1 - c_1\vartheta,
1)$, is $c_1$ staying cells of width $\vartheta$, and if $c_2 \equiv 0 \pmod 4$ and $\vartheta'' > 0$ the rest is a copy of the leg of
$G''$, scaled by $1 - c_1\vartheta$, as far as the first pair of levels sees it: the scaling carries the cut points met before an orbit
closes or leaves the first pair, the fate of every other launch (it closes without climbing, climbs, or neither) and the cells that
do not climb (Figure~\ref{fig:selfsim}). The residue of $c_2$ modulo $4$ enters through a height that returns to its start
exactly when $c_2 \equiv 0$.

\subsection*{Scope}
Finite points outside the classification of Theorem~1 exist: on $(\frac16, \frac14)$, where an orbit passes between two rooms
through a door; on the upper strips of the scales $K \ge 1$ (searched for $K = 1, 2, 3$; the census of Section~I.6
also meets one at $K = 5$); and on the bottom strips, with cells that
leave their scale (one room up, found at $K = 0, 1, 2$, the scales we examined; by steps out of range on $(\frac14, \frac12)$).
Section~\ref{sec:rest} reports them, with the share of the census that the theorems cover (Table~\ref{tab:coverage}), and
Section~\ref{sec:open} poses their classification.

Piecewise isometries whose first-return maps reproduce the family at a renormalized parameter are known (\cite{LV16, Sch14, Hoo13};
see \cite[\S1]{TGII}); Hooper's parameter map is the chain of Ralston's rules used here. The renormalization behind Theorem~2 is weaker than such a
self-similarity of the whole map: behind it is a conjugacy of an induced first-pair system
(Section~\ref{sec:classification}), and it carries the cut points, the fates and the cells that do not climb, and a climbing cell may split. Conditions on
alternate continued-fraction digits also characterise one-sided boundedness of the Aaronson--Keane walk from a single start at
irrational $\theta$ \cite{BR09, Ral14, YZ22}. The link is exact: the rule \eqref{eq:rule} is the window test of
\cite[Theorem~4.2]{AK26} at the rational $\theta_0$, and at irrational $\theta$ the same digit condition says that the
symmetric start $v = 1 - \theta$, the edge of the window, never returns \cite[Theorem~4.4]{AK26}. What \eqref{eq:rule}
adds is that at a rational parameter it governs every launch and the finiteness of the cells.

\subsection*{Notation}
The parameter appears in several coordinates, one for each tool; all are functions of $G$:
\begin{center}\small
\begin{tabular}{lll}
$e = 2G$ & the unfolded orbit & \S\S\ref{sec:everyscale}, \ref{sec:classification}, App.~\ref{app:TG} \\
$\xi = 1/(2G)$ & the scales and the rule \eqref{eq:rule} & \S\S\ref{sec:intro}, \ref{sec:everyscale} \\
$\theta_j = \{1/(2G_j)\}$ & rotations of the rooms & \S\ref{sec:everyscale} \\
\quad ($\theta_0 = \xi - c_K$, bottom strip) & & \\
$\vartheta = 4(\frac12 - G)$ & scale $-1$ by renormalization & \S\ref{sec:classification}, App.~\ref{app:TG} \\[3pt]
$(k_1, k_2, p)$, $t$, $\delta$ & the unfolded orbit & \S\S\ref{sec:fromI}, \ref{sec:classcells} \\
$\lambda_\nu = \pm k_{1,\nu}$, $\Lambda_\nu$ & level and level sum & \S\ref{sec:classcells} \\
$\nu_0$ & hit of the gluing $A$-graze & \S\ref{sec:classcells} \\
$X_m/Q_m$, $\Delta_m$ & convergents of $\xi^*$, their errors & \S\ref{sec:classcells} \\
$u$, $v$ & walk start, chart value & \S\S\ref{sec:fromI}, \ref{sec:everyscale} \\
$\hat\theta = 1/(2G)$ & unreduced, time law & \S\ref{sec:classcells} \\
$\Theta(t) = \frac t{2 + t}$ & renormalized rotation & \S\ref{sec:classification}, App.~\ref{app:TG} \\
$\tilde\theta = 1 - \Theta(t)$ & its complement & App.~\ref{app:TG} \\
$(\tau, p)$ & a displacement & App.~\ref{app:TG}
\end{tabular}
\end{center}
The $p$ of a displacement $(\tau, p)$ (Section~\ref{sec:fromI}) is not the position $p$ of the unfolded orbit.
A launch is a point $s \in (0, 1)$ of the leg; it is the state $(0, s/2)$ of $T_G$, whose position coordinate is $y$. In the
unfolded coordinates (Definition~I.2.4) the position is $p = \pm 2y$; in the rooms (Section~II.4) it is a
height $h$ and a phase in $[0, 1)$, and the walk of Theorem~II.4.2 runs on $u = s/2 + \frac12 - B$, read in each
block through a chart onto the starts of an Aaronson--Keane walk (Section~II.3).

\subsection*{Organisation}
Section~\ref{sec:fromI} collects what we use from \cite{TGI} and \cite{TGII}. Section~\ref{sec:everyscale} proves Theorem~1, and that the corners between the scales are finite points, and
Section~\ref{sec:classification} Theorem~2, with the renormalization proved in Appendix~\ref{app:TG}. Section~\ref{sec:rest}
reports what we have measured outside the theorems, and Section~\ref{sec:open} lists open problems. The numerical statements, in Section~\ref{sec:rest} and in
remarks, are measurements; no proof depends on a computation. The programs that produce them and Figure~\ref{fig:scales} are
deposited at \url{https://github.com/josh-boorstein/billiards}, directory \texttt{tg\_limit\_map/}, release v1.9, archived at
Zenodo as \href{https://doi.org/10.5281/zenodo.25126579}{doi:10.5281/zenodo.25126579}.

\section{What we use from the companion papers}\label{sec:fromI}
This section collects the definitions of \cite{TGI} and \cite{TGII} and the results used most; the last paragraph lists the
other results the proofs use, each cited where it is used. The proofs are in those papers. Throughout, $G \in (0, 1)$ and $e := 2G$.

\emph{The map and its cells} (Definitions~I.2.1 and~I.2.3, Lemma~I.2.2). A state of $T_G$ is $(\mu,
y)$, its \emph{level} $\mu$ and \emph{position} $y$; $T_G(\mu, y) = (\mu + \sgn y,\, y - 2\mu'G - 2n)$, $\mu' = \mu + \sgn y$, $n$ the
integer with $y - \mu'G - n \in [-\frac12, \frac12)$, and $\sgn 0 := -1$. A \emph{launch} is $(0, s/2)$, $s \in (0, 1)$, a point of
the \emph{leg}; the orbit \emph{folds} when $T_G(\mu, y) = \iota(\mu, y) := (-\mu - \sgn y, y)$, and then it retraces itself
under the involution $\iota$: if the fold is first met at step $\ell - 1$, the orbit is periodic of minimal period $2\ell$, and $\ell$
is the \emph{closing hit}. The \emph{itinerary} of a launch is $(\sgn y_\nu, n_\nu)$ up to the fold; a \emph{cell} is a maximal open
interval of launches with one itinerary, and $G$ is a \emph{finite point} if finitely many cells cover $(0, 1)$ up to finitely
many points. A cell \emph{stays at scale $K$} if $|\mu_\nu| \le K + 2$ along it, and \emph{stays} if $|\mu_\nu| \le 1$ (the
\emph{first pair} of levels); it is \emph{in range} if every step has $\delta_{\nu+1} := -\sgn y_\nu\,(n_\nu - n_{\nu-1}) \le 0$,
$n_{-1} := 0$.

\emph{The unfolded orbit} (Definition~I.2.4, Lemma~I.2.5). A state is $(k_1, k_2, p) \in \Z \times 2\Z \times
\R$, the launch is $(0, 0, s)$, and a step from $(k_1, k_2, p)$ is: $g := \sgn p$, $k_1' := -k_1 + g$, $k_2' := -k_2 - 2g\delta$ with
the integer $\delta$ for which $t' := -p + k_1'e + k_2' \in (-1, 1)$, and $p' := -p + 2(k_1'e + k_2')$; so a step reflects $p$ in
the point of $k_1'e + 2\Z$ nearest to it. The orbit \emph{closes} at the first hit with $k_1 = k_2 = 0$. It is the $T_G$-orbit
unfolded, $\mu_\nu = (-1)^{\nu+1}k_{1,\nu}$, $y_\nu = (-1)^\nu p_\nu/2$, with the same cells and step offsets $\delta$; it closes
at hit $\ell$ exactly when the $T_G$-orbit first folds at step $\ell - 1$. The \emph{cut points} are the launches with some $p =
0$ (an \emph{$O$-graze}) or some $t' = \pm 1$ (an \emph{$A$-graze}); the conditions $\sgn p = g$ and $|t'| < 1$ along an
itinerary are its \emph{constraints}.

\emph{Kinks} (\cite[Proposition~0]{TGI}, \cite[Theorem~1]{TGI}, proved in Sections~I.4--I.5; the kinks are
Theorems~I.5.1 and~I.5.4). Along a fixed itinerary every
constraint is, in the coordinates $(e, s)$, a line $s = Ae + C$ with $A, C \in \Z$ and $A \ge 0$, and the slopes do not decrease
along the orbit. As $G$ moves, each end of a cell moves along a line tight there; the \emph{kink} of a cell is the spread of the
slopes of the lines tight at its lower end, and it is the same at its upper end; a cell is \emph{kinked} if its kink is positive.
At a finite point $G^* = r/q$ (always $4 \mid q$) the kinks sum to $(q/2)\chi$ with $\chi$ odd, and as $G$ leaves $G^*$, within an explicit distance
$1/(qA_*)$, $A_*$ the steepest slope of the cells' constraints, the leg opens only at the ends of the kinked cells.

\emph{The Aaronson--Keane walk} (Section~II.3). For $\theta \in [0, 1)$ the walk of the rotation by $\theta$ starts at
$v \in [0, 1)$; $A(\theta)$ is its first-return partition of the starts into \emph{cells}, the starts that never return form
the \emph{non-returning set}, and $\Psi_\theta$ reflects each cell in its centre. Ralston's rules (P), (D), (R2)
(\cite[Lemma~2.1]{AK26}) generate $A(\theta)$: reduce $\theta$ mod $1$, flip $v \mapsto 1 - v$ when $\theta > \frac12$, and for
$0 < \theta < \frac12$ emit the \emph{rung} $[0, 2\theta)$, a cell, and continue at $\theta' = \theta/(1 - 2\theta)$ on the rest, rescaled;
the rotation numbers met form the \emph{chain} of $\theta$. The \emph{window} $W(\theta) := \{v \in [0, 1) : v \le 1 - \theta\}$ is carried
by the rules onto windows (\cite[Lemma~4.1]{AK26}), and for rational $\theta$ it is a union of cells exactly when
$1/\theta = [a_1; a_2, \dots, a_n]$ has $n$ odd, $a_1$ odd and $a_2, \dots, a_n$ even (\cite[Theorem~4.2(i)]{AK26}, the window test). For rational $\theta$ of denominator $D$ every cell is a union of an even number of
\emph{atoms} $[k/D, (k + 1)/D]$, and the non-returning set is non-empty if and only if $D$ is odd, and then is one atom, lying in
$[1 - 2\theta, 1]$ if $\theta < \frac12$ (\cite[Lemma~3.1]{AK26}). The \emph{displacement} of a start is $(\tau, p)$, its return time and the integer $p$ with $u_0 + (\tau - 1)\theta - p \in (0, \frac12]$, read at the
unreduced $\theta$. When $W(\theta)$ is a union of cells, the cells of $A(\theta)$ are listed with their displacements in the continued fraction of
$\theta$ (\cite[Proposition~5.4]{AK26}), and the displacement at $\theta + k$, $k \in \Z$, is $(\tau, p + k(\tau - 1))$
(\cite[Lemma~5.3(P)]{AK26}).

\emph{Rooms and the normal form} (Section~II.4, Theorem~II.4.2). For $G$ in scale $K$ the levels $j, j + 1$
form \emph{room} $j$, $G_j := (2j + 1)G$, and $\theta_j := \{1/(2G_j)\}$. Put $\Sigma_j := G_{j+1} + \dots + G_{K+1}$ and $B :=
(K + 2)^2 G$; the \emph{blocks} $[\Sigma_j, \Sigma_j + G_j]$, $j = K + 1, \dots, 0$, tile $[0, B]$; on block $j$ the \emph{chart}
is $t_j(u) := 1 - (u - \Sigma_j)/G_j$, and $\Phi$ is the involution of $[0, B]$ that is $\Psi_{\theta_j}$ in the chart $t_j$. Let $s_K
:= 2(K + 1)(K + 2)G$ (with $G < \frac12$ if $K = -1$ and $G < \frac16$ if $K = 0$). A launch below $s_K$ folds without reaching level
$K + 2$. A launch above $s_K$ climbs to room $K + 1$ and arrives there at height $0$ and phase $u := s/2 + \frac12 - B$; if $u \in [B,
1 - B)$ it folds without reaching level $K + 3$, and otherwise $u$ lies in $I_0 := (\frac12 - (K + 2)G, \min(B, 1 - B))$ and, with
$v := \Phi(u)$, the orbit climbs to level $K + 3$ if $v < \frac12 - (K + 2)G$, folds if $v \in [\frac12 - (K + 2)G, 1 - B]$, and
otherwise repeats the walk from $1 - v$. On the bottom and the middle strips $B \le \frac12$, so the last case does not occur: an
orbit makes at most one excursion.

\emph{Also used.} From \cite{TGI}: every finite point is rational (Theorem~I.4.6); along an orbit the slopes of the
cut lines grow by $\mu_{\nu+1}$ per half step (Lemma~I.4.2); at $G = r/q$ the leg is cut by a lattice into intervals
that close as a whole or not at all, and those that never close are as many as the intervals modulo $2$
(Lemma~I.4.3); every cell is a palindrome, and the return to the leg reverses it in place, so that the
constraints met in the second half of an orbit are those of the first half at another launch of the cell (Theorem~I.3.4, Corollary~I.3.5); a walk of steps $0, \pm 1$ over a
rotation of finite period, which, if it gains $1$ per period on an open set, stays $\ge 0$ from an open interval of starts
(Lemma~I.4.8); and the uncovered measure near a finite point (Corollary~I.5.2). From \cite{TGII}: on the first
pair of $T_{G'}$, $0 < G' < \frac12$, a step up and a step down compose to the map $F$ of heights and phases, whose visits to
$[0, 2G')$ are the Aaronson--Keane walk of $\theta = \{1/(2G')\}$, an excursion landing at $\Psi_\theta$ of its start
(Lemma~II.3.1); the number of $F$-steps of an excursion is $\hat p$, read off the walk at the unreduced $1/(2G')$
(Lemma~II.3.2); and $\Psi_\theta$ reflects each cell of $A(\theta)$ in its centre (\cite[Corollary~6.2]{AK26}).

\begin{lemma}\label{lem:stay}
Let $G \in (0, 1)$. A closing leg cell stays if and only if $p_\nu > 0$ for $0 \le \nu < \ell$, where $\ell$ is its closing
hit; and then every step has $\delta \le 0$, so the cell is in range.
\end{lemma}

\begin{proof}
A step from $(k_1, k_2, p)$ reflects $p$ in the point $u := k_1'e + k_2'$ of $k_1'e + 2\Z$ nearest to it: $p' = 2u - p$ and
$t' = u - p \in (-1, 1)$. While $p > 0$ we have $g = +1$, and $k_1$ runs $0, 1, 0, 1, \dots$. Suppose $p_{\nu-1} > 0 >
p_\nu$ at a step that does not close. Both lie in $(u - 1, u + 1)$, so $|u| < 1$; if $k_1' = 0$ then $u = k_2'$ is even,
hence $0$, and the step closes. So $k_1' = 1$, and the next step has $k_1'' = -1 - 1 = -2$: the cell leaves the first pair.
Conversely, a cell with $p > 0$ until closure has $|k_1| \le 1$ throughout. On a staying cell every non-closing step has
$u = (p_{\nu-1} + p_\nu)/2 > 0$, so $k_2' > -k_1'e \ge -e > -2$, i.e.\ $k_2' \ge 0$ as $k_2'$ is even; the launch and the
closing step have $k_2 = 0$. With $g = +1$ the rule $k_2' = -k_2 - 2\delta$ gives $\delta = -(k_2 + k_2')/2 \le 0$.
\end{proof}

A launch \emph{climbs} if its orbit leaves the first pair, which by the proof happens when $p$ crosses $0$ with $k_1 = 1$, and a
cell climbs if its launches do. Every cell with a step $\delta > 0$ (an \emph{over-step}) climbs.


\section{Every scale}\label{sec:everyscale}
We keep the notation of Section~II.4: $K \ge -1$, $G$ in scale $K$, the rooms, blocks and charts of
Theorem~II.4.2.

\subsection{The bottom strip}

\begin{theorem}\label{thm:WCFK}
Let $K \ge -1$ and let $G$ lie on the bottom strip of scale $K$, $c_K < \xi < c_K + 1$. Then $G$ is a finite point of $T_G$ all
of whose cells stay at scale $K$ if and only if
\[ \xi = [c_K; a_1, \dots, a_n], \qquad n \text{ odd}, \quad a_1 \text{ odd}, \quad a_2, \dots, a_n \text{ even}, \]
in the expansion whose last digit is at least $2$.
\end{theorem}

Here is why the rule has this shape. On the bottom strip a launch enters only room $0$, where it is reflected in its own cell of
the Aaronson--Keane partition $A(\theta_0)$, $\theta_0 = \xi - c_K$; it folds if the image stays in the window $W(\theta_0) =
[0, 1 - \theta_0]$ and climbs to level $K + 3$ if not. So $G$ is a finite point all of whose cells stay exactly when the edge $1 - \theta_0$ of
the window falls between two cells. With $Y = 1/\theta_0$, the cells at the bottom of $A(\theta_0)$ are rungs of width
$2\theta_0$ (\cite[Lemma~2.1~(R2)]{AK26}), and the edge sits at height $(Y - 1)\theta_0$; it cuts a rung in two exactly when
$\lfloor Y \rfloor$ is even. Past the rungs, Ralston's flip $\theta \mapsto 1 - \theta$ exchanges the window with its complement
and turns the next digit $a_i$ into $a_i + 1$, so the later digits must be even; and the test can end with a success only on the
window's side, where the edge meets the end of the last rung exactly, which forces $n$ odd. Figure~\ref{fig:window} shows one success and one failure.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{fig_window.pdf}
\caption{The window test of Theorem~\ref{thm:WCFK} down Ralston's chain. Each row is $A(\theta)$ at one level of the chain, $\theta$
at the left: rungs of width $2\theta$ (blue), the other cells (grey), the non-returning atom (orange). The black bar is the
image of the window $W(\theta_0)$, the vertical line its edge. Dashed: the part past the rungs, carried onto the next level by
the rungs' renormalization and a flip (D), which reverses it and exchanges the window with its complement. Left: $\theta_0 =
\frac5{17} = [0; 3, 2, 2]$, a point of \eqref{eq:rule}; at the third level the edge ends a rung, so $W(\theta_0)$ is a union of
cells. Right: $\theta_0 = \frac7{23} = [0; 3, 3, 2]$, with $a_2$ odd; at the second level there are two rungs and the edge cuts
the second, so the launches of that rung that lie in the window climb. At $K = -1$ these are $G = \frac{17}{44}$, a finite point
whose cells stay, and $G = \frac{23}{60}$, where some launch reaches level $2$. Computed exactly.}
\label{fig:window}
\end{figure}

\begin{figure}[htbp]
\centering
\includegraphics[width=0.92\textwidth]{fig_uaxis.pdf}
\caption{The phase axis $u$ of Theorem~II.4.2 on the three strips of scale $K = 1$, drawn to scale at three values of
$G$ with the same $\theta_0 = \{\xi\} = \frac5{17}$: $G = \frac{17}{384}$ ($\xi = [11; 3, 2, 2]$, bottom strip),
$G = \frac{17}{316}$ ($\xi = 9 + \frac5{17}$, middle strip), $G = \frac{17}{248}$ ($\xi = 7 + \frac5{17}$, upper strip). In each
row: the blocks of the rooms, which tile $[0, B]$; the phases $u = s/2 + \frac12 - B$ of the launches above $s_K$, split into
$I_0$ and $[B, 1 - B)$, which folds at once; and the fate of a landing $v = \Phi(u)$. Below, room $0$'s block $[B - G, B]$
enlarged, with $A(\theta_0)$ in the chart $v = (B - u)/G$: the rung (blue), the other cells (grey) and the non-returning atom
(orange). On the bottom strip $I_0$ lies in the block and is the window $W(\theta_0)$ in the chart, and landings in
$W^c(\theta_0)$ climb (proof of Theorem~\ref{thm:WCFK}). On the middle strip the whole block lies in $I_0$ and in the fold zone,
so the launches of the atom never fold and never climb (proof of Theorem~\ref{thm:empty}(i)). On the upper strip $B > \frac12$:
the block lies in $(1 - B, B]$, where the walk continues from $1 - v$. The coincidences $\frac12 - (K + 2)G = B - G$ and
$B = \frac12$ are $\xi = c_K$ and $\xi = (K + 2)^2$, the ends of the middle strip. Exact.}
\label{fig:uaxis}
\end{figure}

\begin{proof}
\emph{The window} (Figure~\ref{fig:uaxis}, top). On the bottom strip $B = (K + 2)^2G < \frac12$, so the continuation zone $(1 - B, B]$ of
Theorem~II.4.2 is empty, and $\frac12 - (K + 2)G \ge B - G$ (this is $\xi \ge c_K$), so $I_0 = (\frac12 - (K + 2)G, B)$
lies in room $0$'s block $[B - G, B]$. Here $\theta_0 = \{\xi\} = \xi - c_K$. In the chart $v := t_0(u) = (B - u)/G$ the
launch $u = s/2 + \frac12 - B$ is $s = 4B - 1 - 2Gv$, and $I_0$ is $v \in (0, 1 - \theta_0)$, the interior of $W(\theta_0)$,
since $(B - \frac12 + (K + 2)G)/G = (K + 2)(K + 3) - \xi = 1 - \theta_0$. As $\Phi(u) \le B \le 1 - B$, the walk makes one step: a
launch with $v \in W(\theta_0)$ folds if $v' := \Psi_{\theta_0}(v) \le 1 - \theta_0$, climbs to level $K + 3$ if $v' > 1 -
\theta_0$, and never folds if $v$ is in the non-returning set. The launches outside $I_0$ fold without reaching level $K + 3$
(Theorem~II.4.2). Every cell of $A(\theta_0)$ contained in $W(\theta_0)$ is mapped into itself by $\Psi_{\theta_0}$, so its
launches fold; a cell $(\mathrm{lo}, \mathrm{hi})$ with $\mathrm{lo} < 1 - \theta_0 < \mathrm{hi}$ sends the launches $v \in
(\mathrm{lo}, \min(1 - \theta_0, \mathrm{lo} + \mathrm{hi} - (1 - \theta_0)))$, an interval of positive length, to $v' =
\mathrm{lo} + \mathrm{hi} - v > 1 - \theta_0$: they climb.

\emph{Rational $G$.} Then $\theta_0$ is rational, and $G$ is a finite point all of whose cells stay at scale $K$ if and only if
$W(\theta_0) = [0, 1 - \theta_0]$ is a union of cells of $A(\theta_0)$, up to end points. If a cell straddles $1 - \theta_0$, a set of
positive measure of launches climbs; if the non-returning set (an atom) meets $W(\theta_0)$, a set of positive measure never
folds. Conversely, if $W(\theta_0)$ is a union of cells, every launch off a finite set folds without leaving the levels $\le K +
2$, and by Lemma~I.4.3 and its proof ($T_G$ maps each open lattice cell onto another by a translation) the leg is cut
into finitely many lattice intervals, each with a single itinerary up to the fold; so
finitely many cells cover $(0, 1)$, all staying at scale $K$.

By \cite[Theorem~4.2(i)]{AK26}, applied at $1/\theta_0 = [a_1; a_2, \dots, a_n]$, where $\xi = [c_K; a_1, \dots, a_n]$, the
window $W(\theta_0)$ is a union of cells if and only if $n$ is odd, $a_1$ is odd and $a_2, \dots, a_n$ are even.

\emph{Irrational $G$.} No irrational $G$ is a finite point (Theorem~I.4.6), and an irrational $\xi$ has no finite
expansion, so both sides of the statement are false.
\end{proof}

This is Theorem~1(i). At $K = -1$ the rule has a second form, in the variable $\vartheta = 4(\frac12 - G)$ of Theorem~2, in
which Section~\ref{sec:classification} classifies scale $-1$ a second way: $\vartheta$ lies in the
class $\CF$ of Theorem~2.

\begin{remark}\label{rem:cwcf}
Let $G \in (\frac14, \frac12)$ be rational, $\vartheta = 4(\frac12 - G)$ and $\xi = 1/(2G)$. Then $\vartheta \in \CF$ if and
only if $\xi = [1; a_1, \dots, a_n]$ \textup{(}last digit at least $2$\textup{)} with $n$ odd, $a_1$ odd and $a_2, \dots, a_n$
even, and then
\[ \vartheta = \bigl[0; \tfrac{a_1 + 1}2, 2a_2, \tfrac{a_3}2, 2a_4, \tfrac{a_5}2, \dots, 2a_{n-1}, \tfrac{a_n}2\bigr]. \]
\end{remark}

\begin{proof}
Put $y := 1/(\xi - 1) = [a_1; a_2, \dots, a_n]$. Then $\vartheta = 2 - 4G = 2(\xi - 1)/\xi$, so $1/\vartheta = (y + 1)/2 =
(a_1 + 1)/2 + 1/(2z)$ with $z := [a_2; \dots, a_n]$ (for $n = 1$, $1/\vartheta = (a_1 + 1)/2$). The rule
\[ 2[a; b, c, d, \dots] = [2a; \tfrac b2, 2c, \tfrac d2, \dots], \]
which follows from $2a + 2/(b + 1/w) = 2a + 1/(b/2 + 1/(2w))$ (it goes back to Hurwitz \cite{Hur91}; see \cite[Lemma~5]{VV26}),
applies with integer digits when $a_3, a_5, \dots$ are even.
\emph{If.} With $a_1$ odd, $(a_1 + 1)/2$ is an integer, and $2z \ge 2a_2 \ge 4$; the doubling rule gives the displayed
expansion, of odd length $n$, whose even places carry $2a_k \equiv 0 \pmod 4$. Its last place $n$ is odd, with digit $a_n/2$. To reach even
length: if $a_n = 2$, merge that digit $1$ into the even place before it, $[\dots, 2a_{n-1}, 1] = [\dots, 2a_{n-1} + 1]$,
whose last digit is $\equiv 1 \pmod 4$; otherwise split it, $[\dots, \frac{a_n}2 - 1, 1]$, with last digit $1$. For $n = 1$
the expansion is $[0; \frac{a_1 + 1}2]$ and the split $[0; \frac{a_1 + 1}2 - 1, 1]$ needs $a_1 \ge 3$, which holds as the last
digit of $\xi$ is at least $2$. In every case $\vartheta \in \CF$. \emph{Only if.} Let
$\vartheta = [0; c_1, \dots, c_{2m}] \in \CF$. Write it with odd length and every even place $\equiv 0 \pmod 4$: as
$[\dots, c_{2m-1} + 1]$ if $c_{2m} = 1$, and as $[\dots, c_{2m} - 1, 1]$ if $c_{2m} \ge 5$. Inverting the map ($a_1 = 2c_1 -
1$, $a_k = c_k/2$ at even and $2c_k$ at odd places $k \ge 3$) gives integers, $a_1$ odd and the others even, with last digit
at least $2$; and $a_1 \ge 3$ when the expansion of $\xi$ has length one, since $a_1 = 1$ would be $G = \frac14$.
\end{proof}

The rule has a third form, valid at every scale, in the coordinate $y = |1 - 2\theta|$ in which Ralston's rules are the even
continued fraction map: $\theta_0 = \xi - c_K$ satisfies the digit condition of \eqref{eq:rule} if and only if its numerator and
denominator are odd and $|1 - 2\theta_0|$ lies in the smallest set containing $\frac13$ and closed under $y \mapsto 1/(2 \pm y)$
\cite[Proposition~4.5]{AK26}.

\emph{The top end of the bottom strip.} At $\xi = c_K + 1 = J(J + 1)$, $J := K + 2$, the corner between the scales $K$ and $K +
1$, which lies in neither, the expansion is $[c_K; 1]$, which \eqref{eq:rule} excludes by asking the last digit to be at least $2$.
The corners are finite points too, by a direct argument: at them the whole leg falls freely.

\begin{proposition}\label{prop:corners}
Let $G \in (0, 1)$, $e := 2G$ and $b_i := e\,i(i + 1)$. For each $i \ge 1$ with $b_i \le 1$, every launch $s \in (b_{i-1}, b_i)$
first reaches the fold at step $2i - 1$, with $(\sgn y_\nu, n_\nu) = (+1, 0)$ for $\nu < i$ and $(-1, 0)$ for $i \le \nu \le 2i
- 1$. In particular $G^*_J := 1/(2J(J + 1))$, $J \ge 1$, is a finite point whose leg has exactly $J$ cells, $(b_{i-1}, b_i)$ with
$b_i = i(i + 1)/(J(J + 1))$, $i = 1, \dots, J$; all of them stay at scale $J - 2$, and every step has $\delta = 0$.
\end{proposition}

\begin{proof}
Let $s \in (b_{i-1}, b_i)$ and consider the sequence defined from $(\mu_0, y_0) = (0, s/2)$ by $\mu_{\nu+1} = \mu_\nu + \sgn y_\nu$
and $y_{\nu+1} = y_\nu - e\mu_{\nu+1}$, i.e.\ by Definition~I.2.1 with $n = 0$. The level rises by one while $y > 0$, so
$\mu_\nu = \nu$ and $y_\nu = (s - b_\nu)/2$ for $\nu \le i$; thus $y_\nu > 0$ for $\nu < i$ and $y_i < 0$. From then on, while
$\mu_\nu \ge 1$, the new level is $\ge 0$, so $y$ does not increase and stays negative, and the level falls by one: $\mu_{i + j} =
i - j$ for $0 \le j \le i - 1$, and $y_{2i - 1} = y_i - e\sum_{l = 1}^{i - 1} l = s/2 - ei^2$. Since $s > b_{i-1}$, $y_{2i - 1} >
-\frac12 e\,i(i + 1) = -\frac12 b_i \ge -\frac12$, so every $y_\nu$, $\nu \le 2i - 1$, lies in $(-\frac12, \frac12)$, and so does
$y_{2i} = y_{2i - 1}$ (as $\mu_{2i} = 0$). Hence at every step $\nu \le 2i - 1$ the quantity $y_\nu - \mu_{\nu+1}G = (y_\nu +
y_{\nu+1})/2$ lies in $(-\frac12, \frac12)$, which is exactly the condition that the integer of Definition~I.2.1 is $n_\nu =
0$: the sequence is the $T_G$-orbit of $(0, s/2)$ up to step $2i - 1$.

By Definition~I.2.1, $T_G(\mu, y) = (-\mu - \sgn y, y)$ holds if and only if $\mu = -\sgn y$ and $n = 0$. For $\nu < i$
we have $y_\nu > 0$ and $\mu_\nu = \nu \ge 0 \ne -1$; for $i \le \nu \le 2i - 2$, $y_\nu < 0$ and $\mu_\nu = 2i - \nu \ge 2 \ne 1$;
at $\nu = 2i - 1$, $y < 0$, $\mu = 1$ and $n = 0$. So the fold is first reached at step $2i - 1$. Then $\delta \equiv 0$ by
Definition~I.2.3, and $|\mu_\nu| \le i$, also on the second half of the period, which retraces the first under $\iota$
(Lemma~I.2.2).

At $G = G^*_J$ we have $b_J = 1$, so the $J$ intervals cover $(0, 1)$ up to the points $b_i$, and their itineraries differ (they
have different lengths). A cell is an open interval on which the itinerary is constant; it meets some $(b_{i-1}, b_i)$ in an open
set, so it carries that interval's itinerary and, being open, contains no $b_h$ (whose neighbourhoods carry two itineraries); so
it lies in $(b_{i-1}, b_i)$, and by maximality equals it. Thus the leg has exactly these $J$ cells, and $|\mu| \le i \le J$ is
staying at scale $J - 2$.
\end{proof}

The $J = K + 2$ cells of the corner are the count of Theorem~1(iii) at $n = 1$, $a_1 = 1$.

\subsection{The empty strips}

\begin{theorem}\label{thm:empty}
\begin{enumerate}
\item Let $K \ge 0$. No point $G$ of the middle strip of scale $K$, $(K + 2)^2 \le \xi \le c_K$, is a finite point of $T_G$.
\item No $G \in (\frac18, \frac16)$ is a finite point of $T_G$ all of whose cells stay at scale $0$.
\end{enumerate}
\end{theorem}
Part (ii) is what the rooms give on the part of the upper strip of scale $0$ below $\frac16$; that $(\frac18, \frac16)$ contains no
finite point at all, staying or not, is the case $K = 0$ of \cite[Cor.~1]{TGV}, whose top strip of scale $0$ it is.

\begin{proof}
(i) (Figure~\ref{fig:uaxis}, middle.) On the middle strip $B \le \frac12 \le 1 - B$, and $\frac12 - (K + 2)G \le B - G$ (this is $\xi \le c_K$), so room $0$'s block
$[B - G, B]$ lies in the closure of $I_0$, and $I_0 \subset [\frac12 - (K + 2)G, 1 - B]$, the fold zone. (For $K = 0$ this is $[3G,
4G] \subset [\frac12 - 2G, 4G]$ for $G \in [\frac1{10}, \frac18]$.)

If $G$ were a finite point of $T_G$, then $G = r/q$ with $4 \mid q$ by
Theorem~I.4.6. (In particular this excludes $\xi = c_K$, where $q = 2c_K \equiv 2 \pmod 4$, as $c_K = (K + 2)(K + 3)
- 1$ is odd.) Then $r$ is odd, $\gcd(q/2, r) = 1$, and $\theta_0 = \{q/(2r)\}$ has the odd denominator $r$, so by
\cite[Lemma~3.1]{AK26} $A(\theta_0)$ has a non-returning atom. In the chart $t_0$ it lies in room $0$'s block, inside $I_0$: a set of
positive measure of launches never folds and never climbs (in the walk of Theorem~II.4.2(ii) both happen only at a
landing $v = \Phi(u)$, and $\Phi$ is not defined on the non-returning set), so their orbits stay at levels $\le K + 2$ and never
close at any level: a contradiction.


(ii) Let $G \in (\frac18, \frac16)$, so $K = 0$, $\xi \in (3, 4)$, and suppose $G$ is a finite point all of whose cells stay at
scale $0$. By Theorem~I.4.6, $G = r/q$ with $4 \mid q$. Here $\theta_1 = 1/(6G) - 1 \in (0, \frac13)$. Since $1 - 4G < 4G$, $I_0 =
(\frac12 - 2G, 1 - 4G)$, and its part in room $1$'s block $[0, 3G]$ ends at $u = \frac12 - 2G$, i.e.\ at $t_1 = \epsilon_1 := \frac23 -
\theta_1$. Let $D_1$ be the denominator of $\theta_1 = (q - 6r)/(6r)$. If $3 \nmid q$, then $D_1 = 3r$ and $\epsilon_1 D_1 = 5r - q/2$ is odd; if
$3 \mid q$, then $D_1 = r$ and $\epsilon_1 \notin \frac1{D_1}\Z$, as $10r - q \not\equiv 0 \pmod 3$. In both cases $D_1$ is odd, so by
\cite[Lemma~3.1]{AK26} the non-returning atom of $A(\theta_1)$ lies in $[1 - 2\theta_1, 1]$, above $\epsilon_1$ (as $\theta_1 < \frac13$), and the
cells below it end at even multiples of $1/D_1$. So $\epsilon_1$ is interior to a cell $[a, b]$, which is a rung of width $2\theta_1$
(every cell below $1 - 2\theta_1$ is one; proof of \cite[Lemma~3.1]{AK26}). Its reflection maps $(a, \min(\epsilon_1, a + b - \epsilon_1))$
onto points above $\epsilon_1$, i.e.\ to $v < \frac12 - 2G$: these launches climb at the first step. They are launches of $I_0$:
$a > \epsilon_1 - 2\theta_1 = \frac23 - 3\theta_1 > \frac13 - 2\theta_1$, which is $t_1(1 - 4G)$, the lower end of room $1$'s part of $I_0$ in the
chart $t_1$ when $G \ge \frac17$ (for $G < \frac17$ that lower end is $0$). A set of positive measure of launches climbs, a
contradiction.
\end{proof}

\subsection{Cells at a class point}\label{sec:classcells}
At a point of the class \eqref{eq:rule} the cells can be written down, together with the constraints tight at their ends; this
is what Theorem~1(iii) reads off, and what the lift of \cite{FPC} glues. Its proof also uses the time law of the
Aaronson--Keane walk (Lemma~II.3.2, Section~II.3).
Fix $K \ge -1$ and a point $G^* = r/q$ of the class of Theorem~\ref{thm:WCFK}, so $\xi^* = 1/(2G^*) = [c; a_1, \dots, a_n]$ with
$c := c_K$. Put $e^* := 2G^*$, $\mathcal T_K := (c + 1)/2 = (K+2)(K+3)/2$, $B := (K+2)^2G^*$ and $s_K := (K+1)(K+2)e^*$. By
Theorem~I.4.6, $4 \mid q$, so the numerator $r$ is odd; put $b := q/2 - rc$, so that $\theta_0 = \xi^* - c = b/r$ in lowest terms
($\gcd(b, r) = \gcd(q/2, r) = 1$). At $K = -1$, $c = 1$, $s_K = 0$ and $B = G^*$, and by Remark~\ref{rem:cwcf} the class is
$G^* = \frac12 - \vartheta^*/4$ with $\vartheta^* \in \CF$. For an itinerary $w$ let $I_w(e)$ be the set of launches whose orbit at $e$
follows $w$ up to closure. Every constraint of $w$ is affine in $(s, e)$ with $s$-coefficient $\pm1$, so $I_w(e)$ is an open
interval whose ends are the maximum, resp.\ minimum, of finitely many affine functions, the zero lines of its constraints; and
if $s_0$ is interior to $I_w(e_0)$, then $s_0 \in I_w(e)$ for $e$ near $e_0$, since strict constraints persist. Along an unfolded orbit write $\lambda_\nu := (-1)^{\nu+1}k_{1,\nu}$, which is
the level $\mu_\nu \ge 0$ (Lemmas~I.2.5 and~I.4.2), and $\Lambda_\nu := \sum_{i \le \nu} \lambda_i$, the $U_\nu$ of
Lemma~I.4.2.

\begin{lemma}[Cells at a class point]\label{lem:classcells}
$G^*$ is a finite point of $T_G$ in range, its cells tile $(0, 1)$ in order, and:
\begin{enumerate}
\item the \emph{gluing cell} $C_g = (s_K, \mathrm{hi})$ is the lowest cell above $s_K$ \textup{(}at $K = -1$ the bottom
cell\textup{)}. Along its itinerary $\lambda_\nu = \min(\nu, 2K + 4 - \nu)$ with $\delta = 0$ and $k_2 = 0$ for $1 \le \nu \le
2K + 3$; for some $N \ge 2$ the hits $2K + 3, \dots, 2K + 3 + 2N$ form a \emph{core}, with $\lambda = 1$ at odd and $\lambda = 0$ at
even hits; the last $2K + 3$ steps are the first $2K + 3$ reversed, and $\ell = 2N + 4K + 6$ \textup{(}Figure~II.1 shows it at
$G^* = \frac3{68}$, $K = 1$\textup{)};
\item exactly two constraints are tight at $s_K$, besides the end $s > 0$ of the leg at $K = -1$, which lies on the zero line
of $p_0 = s$: the $O$-graze $p_{K+1} = 0$ and the $A$-graze $t_{\nu_0} = \pm1$, where $\nu_0 := q/2 - (K+1)(K+2)$ is even and is a hit of the
core, with $k_{1,\nu_0} = 0$; exactly their images under the reversal of Corollary~I.3.5 are tight at $\mathrm{hi}$; their
zero lines are $s = (K+1)(K+2)e$ and $s = (2(K+1)(K+2) + \nu_0)e + \mathrm{const}$, so the difference $\gamma(e)$ of the two launch heights
has $\gamma'(e^*) = (K+1)(K+2) + \nu_0 = q/2$;
\item every end in $(0, 1)$ of a cell other than $C_g$ has exactly one tight constraint, and at every junction the two adjacent cells share
their first $\nu - 1$ steps and either take adjacent steps at hit $\nu$ \textup{(}same sign, $\delta$ differing by
one\textup{)} or both have $p_{\nu-1} = 0$ there; at the lower end of $C_g$ \textup{(}$K \ge 0$\textup{)} the cell below shares
hits $1, \dots, K + 1$ with $C_g$ and both have $p_{K+1} = 0$, and at its upper end the first cut met is $t_{\ell - \nu_0}$.
\end{enumerate}
\end{lemma}

The idea is this. The gluing cell climbs the rooms, makes one excursion through room $0$ (the core, where the level alternates
$1, 0$), and comes back down reversed (Steps 1--3, from the normal form and the reversal). At its lower end $s_K$ the $O$-graze
$p_{K+1} = 0$ is tight by the choice of $s_K$. Along the core the rounding constraint at hit $\nu$ sits at $\pm(\nu + (K+1)(K+2))e^*$ modulo $2$,
advancing by $e^* = 2r/q$ per hit, so $|t_\nu| = 1$ exactly at $\nu \equiv \nu_0 \pmod q$. The time law and the list of the cells of the
Aaronson--Keane walk on the class \cite[Proposition~5.4]{AK26} give the length of the core exactly (Step 4): in the
convergents $X_m/Q_m$ of $\xi^*$ it ends $X_n - 2X_{n-1} - c \ge 1$ hits after $\nu_0$, and before $\nu_0 + q$, so it holds exactly one hit
$\nu \equiv \nu_0$; and it is short enough, $\mathcal T_K + N < q/2$, to hold no zero of $p$. The kink is the difference of the slopes of the two lines, $(K+1)(K+2) + \nu_0 = q/2$. The same count
gives every cell its closing time (Corollary~\ref{cor:classcount}).

\begin{proof}
\emph{Step 1: the cells.} By Theorem~II.4.2 and the proof of Theorem~\ref{thm:WCFK}, the cells of $G^*$ are the rungs
$R_j := (j(j+1)e^*, (j+1)(j+2)e^*)$, $0 \le j \le K$ (none at $K = -1$), whose launches fold down the ladder; the cells in $(s_K, 4B - 1)$, the
images under $s = 4B - 1 - 2G^*v$ of the cells of $A(\theta_0)$, all contained in $W(\theta_0)$; and the top cell $(4B - 1, 1)$, where
$u \in [B, 1 - B)$ and the orbit folds at once. They tile $(0, 1)$. On the open bottom strip the cut points of $T_G$ in $(s_K, 4B -
1)$ are exactly the ends of the cells of $A(\theta_0)$ in $W(\theta_0)$: the itinerary of room $0$'s excursion is the first pair of
$T_G$, whose cuts are those of $A(\theta_0)$ (Lemma~II.3.1); the part before it is strict on $(s_K, 4B - 1]$ by
Step~2, and the part after it is strict as well, since by Corollary~I.3.5 the rounding constraint of hit $\ell -
\nu$, resp.\ the sign constraint of hit $\ell + 1 - \nu$, at a launch of the cell is that of hit $\nu$ at another launch of the same cell. The gluing cell $C_g$ is the cell of $A(\theta_0)$ at the top end $v = 1 - \theta_0$ of $W(\theta_0)$, i.e.\ the lowest cell
above $s_K$, since $v = 1 - \theta_0$ is $s = s_K$.

\emph{Step 2: ladder words.} Since $k_2$ stays even, the recursion $p_\nu = -p_{\nu-1} + 2(k_{1,\nu}e + k_{2,\nu})$ gives by induction
\[ p_\nu \in (-1)^\nu(s - 2\Lambda_\nu e) + 4\Z, \qquad t_\nu \in (-1)^\nu\bigl(s - (\Lambda_\nu + \Lambda_{\nu-1})e\bigr) + 2\Z, \]
with no lattice term while $k_2 \equiv 0$. For $s \in [s_K, 4B - 1]$ the word with $\lambda_\nu = \min(\nu, 2K + 4 - \nu)$, $1 \le \nu
\le 2K + 3$, all of whose steps have $\delta = 0$, satisfies every constraint strictly, except $p_{K+1} = 0$ at $s = s_K$. Indeed
$\Lambda_\nu = \nu(\nu + 1)/2$ for $\nu \le K + 2$ and $\Lambda_{2K+3} = (K+2)^2$. The sign constraints on the ascent read $s > \nu(\nu+1)e$,
strict except for $\nu = K + 1$ at $s_K$; on the descent $2\Lambda_\nu e \ge 2\mathcal T_K e = (K+2)(K+3)e > 4B - 1$, which is the upper bound
$2(K+1)(K+2)G^* < 1$ of the scale. For the rounding constraints, $\Lambda_\nu + \Lambda_{\nu-1} \le 2(K+2)^2 - 1$ and $s_K - (2(K+2)^2 - 1)e^* = -ce^*$,
so $s - (\Lambda_\nu + \Lambda_{\nu-1})e + 1 \ge 1 - ce^* = \theta_0/(c + \theta_0) > 0$ on $[s_K, 1)$, and $(\Lambda_\nu + \Lambda_{\nu-1})e - s + 1 > 0$
as $s < 1$. At hit $2K + 3$, $p_{2K+3} = 4B - s > 0$, so the next step has $g = +1$ and $k_1 = 0$: the orbit enters the first pair (at $K = -1$ it is there from the start).
As $\delta$ is unique off the cut set, every cell above $s_K$ begins with this word. The rungs and the top cell are truncated
ladders (up to level $j + 1$, resp.\ $K + 2$, and down), by the same computation, with all $\delta = 0$.

\emph{Step 3: core and suffix.} For $s$ in a cell in $(s_K, 4B - 1)$ the state after hit $2K + 3$ is $(k_1, k_2, p) = (1, 0, 4B - s)$, the state after
hit $1$ of the launch $s' := s + 2e - 4B$, virtual ($s' < 0$) for $K \ge 0$ and $s$ itself for $K = -1$; its first-pair start is the start of room $0$'s excursion in
Theorem~II.4.2. So hit $2K + 2 + i$ is hit $i$ of $s'$, and by Lemma~II.3.1 the excursion makes $N$ steps of $F$,
returns to height $0$ after hit $2K + 2 + 2N$ and climbs at hit $2K + 3 + 2N$. These hits $2K + 3, \dots, 2K + 3 + 2N$ form the
\emph{core}: $\lambda = 1$ at odd and $\lambda = 0$ at even hits, and $g = +1$ at its $2N$ steps after the first. By Theorem~I.3.4 the cell is palindromic, and the reversal maps
maximal runs of steps with $g = +1$ to runs of the same length. After the core the orbit climbs to the top room and folds down the
chain (Theorem~II.4.2); as $g_\nu = (-1)^{\nu+1}(\mu_\nu - \mu_{\nu-1})$ (Lemma~I.2.5), $g$ is $+1$ there on at most
two consecutive steps, while the core has $2N > 2$ such steps ($N \ge \tau \ge 2$: the $N$ steps of $F$ include the $\tau$ visits,
proof of Lemma~II.3.2). So the core is its own image (at $K = -1$, where $g = +1$ on every step, directly: the landing state after the core folds,
Lemma~II.3.1(iv)), the last $2K + 3$ steps are the first $2K + 3$ reversed, and $\ell = 2N + 4K +
6$. Nothing here is special to $C_g$: every cell in $(s_K, 4B - 1)$ has a core and closes at hit $2N + 4K + 6$, with $N$ the number of
steps of $F$ of its own excursion. In particular $\lambda \ge 0$ on every cell ($\lambda_{\ell - \nu} = \lambda_\nu$, as $\ell$ is even). On the core the argument of
Lemma~\ref{lem:stay} gives $\delta \le 0$; elsewhere $\delta = 0$. So every cell is in range.

\emph{Step 4: the length of the core.} Let $X_m/Q_m$ be the convergents of $\xi^* = [c; a_1, \dots, a_n]$, with $X_{-1}/Q_{-1} = 1/0$
and $X_0/Q_0 = c/1$; so $X_n = q/2$ and $Q_n = r$, and $P_m := X_m - cQ_m$ are the numerators of the convergents $P_m/Q_m$ of $\theta_0 =
[0; a_1, \dots, a_n]$. Put $\tilde a_1 := a_1 - 1$ and $\tilde a_i := a_i$ for $i \ge 2$. By Step~1 and \cite[Proposition~5.4]{AK26} the cells
in $(s_K, 4B - 1)$ are the images of the cells of the blocks $i$ of $A(\theta_0)$ with $i$ odd; the $j$-th cell of block $i$, $1 \le j \le \tilde a_i/2$,
has displacement $(\tau, p) = (\beta Q_{i-1} + Q_{i-2}, \beta P_{i-1} + P_{i-2})$ at $\theta_0$: its return time $\tau$ and $p = p_{\theta_0}(u_0)$, the
integer of Lemma~II.3.2 at $\theta_0$, where $\beta := 2j$ if $i = 1$ and $\beta := 2j - 1$ if $i \ge 2$
(\cite{AK26} writes $\ell$ for $p$). By Lemma~II.3.2 the excursion of such a cell makes $N = p_{\hat\theta}(u_0)$ steps of $F$ at
the unreduced $\hat\theta = \xi^* = \theta_0 + c$, which is $p + c(\tau - 1)$ by \cite[Lemma~5.3(P)]{AK26}; so
\[ N = \beta X_{i-1} + X_{i-2} - c. \]
The cell at the top end $v = 1 - \theta_0$ of $W(\theta_0)$, i.e.\ $C_g$ (Step~1), is the last cell of block $n$, with $\beta = a_n - 1$ (also when
$n = 1$); so $C_g$ has $N = X_n - X_{n-1} - c$, and $\mathcal T_K + N = q/2 - X_{n-1} - (c - 1)/2 < q/2$, as $X_{n-1} \ge X_0 = c \ge 1$.
Its core ends at hit $2K + 3 + 2N = \nu_0 + \sigma$, by $(K+1)(K+2) + 2K + 3 = c$, where
\[ \sigma := X_n - 2X_{n-1} - c \ge 1: \]
for $n = 1$, $\sigma = 1 + c(a_1 - 3)$ and $a_1 \ge 3$, as the last digit is at least $2$; for $n \ge 3$, $\sigma = (a_n - 2)X_{n-1} + X_{n-2}
- c \ge X_{n-2} - c = c(Q_{n-2} - 1) + P_{n-2} \ge P_1 = 1$. And $\nu_0 \ge 2K + 4$, as $q/2 = rc + b \ge c + 1$. So $\nu_0$ lies in the
core of $C_g$, and the core ends before hit $\nu_0 + q$, as $\sigma < X_n = q/2$.

\emph{Step 5: every end of a cell other than $C_g$ is affine in $e$ near $e^*$.} The rung ends $j(j+1)e$ and $4B - 1 =
2(K+2)^2e - 1$ are affine. For $G$ near $G^*$ on the open bottom strip the cells above $s_K$ are the images of the cells of
$A(\theta_0)$ in $W(\theta_0)$ (proof of Theorem~\ref{thm:WCFK}), and each cell of $A(\theta_0^*)$ in $W(\theta_0^*)$ other than $C_g$
is the image of a rung $[0, 2\theta^{(k)})$ of some level $k$ of the chain under the maps $v = 2\theta + (1 - 2\theta)v'$ (R2) and $v = 1 -
v'$ (D) (\cite[Lemmas~2.1 and~4.1]{AK26}). These maps are valid on a neighbourhood of $\theta_0^*$ (the conditions
$\theta^{(i)} < \frac13$, $\theta^{(i)} > \frac12$ at the levels before the end are open), and they carry ends affine in $\theta^{(i+1)}$ to ends
affine in $\theta^{(i)}$: $2\theta + (1 - 2\theta)(a + b'\theta/(1 - 2\theta)) = a + (2 - 2a + b')\theta$. So these ends are $a + b'\theta_0$,
and $s = 4(K+2)^2G - 1 - 2G(a + b'(1/(2G) - c))$ is affine in $G$. As strict constraints persist, the
set $I_w(e)$ of launches with the itinerary $w$ of the cell is that cell.

\emph{Step 6: junctions.} If an end of $I_w$ is affine near $e^*$, every constraint tight there has the graph of that end as its
zero line (it is affine, on one side of the end, and equal to it at $e^*$); so it suffices that no two constraints of a cell share a
zero line. The zero lines of
the $p$-constraints are $s = 2\Lambda_\nu e + C$, $C \in 4\Z$, and those of the $t$-constraints $s = (\Lambda_\nu + \Lambda_{\nu-1})e + C$, $C$
odd. On every cell $\lambda \ge 0$ (Lemma~I.4.2) and consecutive levels differ by $1$, so $\Lambda$ is nondecreasing,
strictly where $\lambda \ge 1$, and $\Lambda_\nu + \Lambda_{\nu-1}$ is strictly increasing, as $\lambda$ never vanishes twice running. The two sides $t_\nu = 1$ and $t_\nu = -1$ of one window have zero lines differing by $2$ in $C$, and $p$- and
$t$-lines differ in the parity of $C$. The only pairs of $p$-constraints with equal slopes are $(p_{\nu-1}, p_\nu)$ with $\lambda_\nu = 0$, and they share a zero
line only if $p_\nu = -p_{\nu-1}$; but then $\lambda_{\nu-1} = \lambda_{\nu+1} = 1$, so $g_\nu = (-1)^\nu(\lambda_{\nu-1} - \lambda_\nu)$ and
$g_{\nu+1} = (-1)^{\nu+1}(\lambda_\nu - \lambda_{\nu+1})$ are equal: $p_{\nu-1}$ and $p_\nu$ have the same sign, which is impossible. With Step 5, every end of a cell other than
$C_g$ has exactly one tight constraint (the sides of $s_K$ and $\mathrm{hi}$ belonging to the neighbours of $C_g$ included). At a junction $s_0$ of two cells let $\nu$ be the first hit at which the orbit of
$s_0$ meets a cut: the two cells agree up to hit $\nu - 1$, the cut is the only tight constraint of each, so they take adjacent steps
at hit $\nu$ ($t_\nu = \pm1$, $\delta$ differing by one) or both see $p_{\nu-1} = 0$. This is (3) away from $C_g$.

\emph{Step 7: the tight constraints at $s_K$.} On the first $2K + 3$ steps only $p_{K+1}$ is tight (Step 2). On the core $\Lambda_\nu =
(K+2)^2 + \lfloor (\nu - 2K - 3)/2 \rfloor$, so, with $j := \lfloor (\nu - 2K - 3)/2 \rfloor \le N$,
\[ t_\nu(s_K) \in (-1)^{\nu+1}\bigl(\nu + (K+1)(K+2)\bigr)e^* + 2\Z, \qquad p_\nu(s_K) \in \mp 2(\mathcal T_K + j)e^* + 4\Z. \]
As $e^* = 2r/q$ with $r$ odd and $4 \mid q$, $|t_\nu| = 1$ if and only if $\nu \equiv \nu_0 \pmod q$, and $p_\nu = 0$ forces $q \mid \mathcal T_K + j$.
By Step 4, $0 < \mathcal T_K + j < q$, so the core contains no zero of $p$; and since $\nu_0 < q$ and the core ends before $\nu_0 + q$, the
only hit of the core at which a rounding constraint can be tight is $\nu_0$, if $\nu_0$ lies in the core. For the last $2K + 3$ hits use Corollary~I.3.5: at $s_K$ the rounding constraint of hit $\ell - \nu$ ($1 \le \nu \le 2K + 2$) and the
sign constraint of hit $\ell - \nu$ ($0 \le \nu \le 2K + 2$) are those of hit $\nu$, resp.\ hit $\nu + 1 \le 2K + 3$, at $\mathrm{hi}
= p_{\ell - 1}(s_K) \in (s_K, 4B - 1]$, strict by Step 2 (as $\mathrm{hi} > s_K$); at hit $\ell$, $t_\ell = -\mathrm{hi}$ and $p_{\ell -
1} = \mathrm{hi} > 0$. So the constraints tight at $s_K$ are $p_{K+1} = 0$ and at most $t_{\nu_0} = \pm1$. By Step~4, $\nu_0$ lies in the core; inside $C_g$
the constraint is strict, $|t_{\nu_0}| < 1$, so $|t_{\nu_0}(s_K)| \le 1$ by continuity, and the congruence above gives $|t_{\nu_0}(s_K)| = 1$.
As $\nu_0 = q/2 - (K+1)(K+2)$ with $4 \mid q$ and $(K+1)(K+2)$ even, $\nu_0 \ge 2K + 4$ is even, so $k_{1,\nu_0} = 0$. So exactly
$p_{K+1} = 0$ and $t_{\nu_0} = \pm1$ are tight at $s_K$, and exactly their images under the reversal at $\mathrm{hi}$. Their zero lines are
$s = (K+1)(K+2)e$ and $s = (2(K+1)(K+2) + \nu_0)e + \mathrm{const}$, since $\Lambda_{\nu_0} + \Lambda_{\nu_0-1} = 2(K+1)(K+2) + \nu_0$; so $\gamma'(e^*) =
(K+1)(K+2) + \nu_0 = q/2$. This is (2). Finally, the ends of $C_g$ in (3):
at the lower end of $C_g$ the rung $R_K$ and $C_g$ share hits $1, \dots, K + 1$ and both have $p_{K+1} = 0$ (at $K = -1$ this end
is the end $s = 0$ of the leg, and there is no cell below); at its upper end the
first cut met by the orbit of $\mathrm{hi}$ is $t_{\ell - \nu_0}$, since $\nu_0 > K + 1$: the other constraint of $C_g$ tight at $\mathrm{hi}$,
the image of $p_{K+1}$, is the sign constraint of hit $\ell - K - 1 > \ell - \nu_0$. So the two cells agree up to hit $\ell - \nu_0 - 1$, and as
the cell above has one tight constraint at $\mathrm{hi}$ (Step 6), they take adjacent steps at hit $\ell - \nu_0$.
\end{proof}

\begin{figure}[htbp]
\centering
\includegraphics[width=0.95\textwidth]{fig_classpoint.pdf}
\caption{The cells near the point $G^* = \frac5{52}$ of \eqref{eq:rule}, $\xi^* = [5; 5]$, $K = 0$, over $|G - G^*| \le \eta =
\frac1{2392}$ (Corollary~I.5.2); the leg has $4$ cells (Theorem~1(iii)), and the frame shows $\frac13 < s < \frac35$.
Every boundary is a constraint line of its cell. Only the gluing cell $C_g = (\frac5{13}, \frac6{13})$, the lowest cell above
$s_K = \frac5{13}$, is kinked (orange). At each of its ends two constraints are tight (dashed). At $s_K$ these are the
$O$-graze $p_1 = 0$ and the $A$-graze $t_{24} = \pm 1$ of Lemma~\ref{lem:classcells}(ii), of slopes $2$ and $28$ per unit of
$e = 2G$ (per unit of $G$ they double); at the upper end the slopes are $18$ and $44$. At both ends they differ by $q/2 = 26$,
the kink. As $G$ moves off $G^*$ the leg opens only at the two ends of $C_g$ (white): at the lower end for $G > G^*$, at the
upper end for $G < G^*$; the uncovered length is $2|G - G^*| \cdot \frac q2$. Exact.}
\label{fig:classpoint}
\end{figure}

\begin{corollary}\label{cor:classk1}
At every point $G^* = r/q$ of the class \eqref{eq:rule} exactly one cell is kinked: the gluing cell $C_g$, with kink $q/2$. So
$\sum_i \kappa_i = q/2$, i.e.\ $\chi = 1$ in Theorem~I.5.4.
\end{corollary}

\begin{proof}
The kink of a cell is the spread of the slopes of the lines tight at one of its ends, the same at both ends
(Theorem~I.5.1(ii)). By Lemma~\ref{lem:classcells}(iii) every end in $(0, 1)$ of a cell other than $C_g$ has exactly one
tight constraint, hence one line. Every cell other than $C_g$ has an end in $(0, 1)$ (the bottom end $s = 0$ of the lowest cell
carries the box $s > 0$ and $p_0 = s$, which lie on one line), so its kink is $0$. At $s_K$, by Lemma~\ref{lem:classcells}(ii), the
tight lines are $s = (K+1)(K+2)e$ and $s = (2(K+1)(K+2) + \nu_0)e + \mathrm{const}$ (at $K = -1$ the box $s > 0$ lies on the first), so
$\kappa(C_g) = (K+1)(K+2) + \nu_0 = q/2$.
\end{proof}

\begin{corollary}\label{cor:classcount}
Let $G^* = r/q$ be a point of the class \eqref{eq:rule}, $\xi^* = [c_K; a_1, \dots, a_n]$, with $X_m/Q_m$, $\tilde a_i$ and $\beta$ as in Step~4 of the
proof of Lemma~\ref{lem:classcells}, $\Delta_m := |Q_m\xi^* - X_m|$ and $E_i := \sum \tilde a_k \Delta_{k-1}$ over the odd $k < i$. The leg has exactly
\[ K + \tfrac12\bigl(3 + a_1 + a_3 + \dots + a_n\bigr) \]
cells:
\begin{enumerate}
\item the $K + 1$ rungs $R_j$, $0 \le j \le K$, closing at hit $2j + 2$, and the top cell $(4B - 1, 1)$, closing at hit $2K + 4$;
\item for each odd $i \le n$ and $1 \le j \le \tilde a_i/2$ the cell
\[ \bigl(4B - 1 - 2G^*(E_i + 2j\Delta_{i-1}),\ 4B - 1 - 2G^*(E_i + 2(j - 1)\Delta_{i-1})\bigr) \]
of length $4G^*\Delta_{i-1}$, closing at hit $2(\beta X_{i-1} + X_{i-2}) - 2(K+1)(K+2)$; the gluing cell is the cell $i = n$, $j = \tilde a_n/2$.
\end{enumerate}
So there are $\frac12(a_1 - 1) + \frac12(a_3 + \dots + a_n)$ cells in $(s_K, 4B - 1)$ \textup{(}the sum over $a_3, \dots, a_n$ is empty if $n = 1$\textup{)},
and the cell $(i, j)$ corresponds to the intermediate fraction $(\beta X_{i-1} + X_{i-2})/(\beta Q_{i-1} + Q_{i-2})$ of $\xi^*$: its numerator is
$N + c$, with $N$ the number of steps of $F$ of the cell's excursion, and its denominator is the return time of the walk. By the formula the closing
times increase strictly from the top of the leg down to the gluing cell. At $K = -1$ the count is that of Theorem~2.
\end{corollary}

\begin{proof}
By Step~1 of the proof of Lemma~\ref{lem:classcells} the cells are the rungs, the top cell, and the images under $s = 4B - 1 - 2G^*v$ of the cells
of $A(\theta_0)$ in $W(\theta_0)$. The rungs and the top cell are the truncated ladders of Step~2, up to level $j + 1$, resp.\ $K + 2$, and
down; counting their hits gives $2j + 2$, resp.\ $2K + 4$. By \cite[Proposition~5.4]{AK26} at $\theta_0$, whose convergents are
$P_m/Q_m$ with $|Q_m\theta_0 - P_m| = \Delta_m$, the cells of $W(\theta_0)$ are the blocks with $i$ odd, stacked upward from $v = 0$: the $j$-th
cell of block $i$ is $v \in (E_i + 2(j - 1)\Delta_{i-1}, E_i + 2j\Delta_{i-1})$; its image is the stated interval. By Steps~3 and~4 it closes at hit
$2N + 4K + 6$ with $N = \beta X_{i-1} + X_{i-2} - c$, and $-2c + 4K + 6 = -2(K+1)(K+2)$. The cells of $W(\theta_0)$ number $\frac12(a_1 - 1) +
\frac12(a_3 + \dots + a_n)$ (\cite[Corollary~5.1]{AK26}), which with the $K + 1$ rungs and the top cell gives the count. At $K = -1$
the count is $\frac12(1 + a_1 + a_3 + \dots + a_n)$, which is Theorem~2's $c_1 + c_3 + \dots + 1$ read through
Remark~\ref{rem:cwcf} (see the paragraph after Lemma~\ref{thm:class}).
\end{proof}

Since $\beta \le a_i - 1$, $\beta X_{i-1} + X_{i-2} < X_i \le X_n = q/2$, so every closing hit is less than $q - 2(K+1)(K+2)$:
on the class, this answers Problem~2 of Section~I.6 (bound the closing hits in terms of $q$).

\begin{proof}[Proof of Theorem~1]
(i) is Theorem~\ref{thm:WCFK}, (ii) is Theorem~\ref{thm:empty}(i), and (iii) is Corollaries~\ref{cor:classk1} and~\ref{cor:classcount}.
\end{proof}

\emph{Consequence for the billiard.} A finite point is \emph{non-degenerate} \cite[Def.~4.1]{FPC} if it is in range
(Definition~I.2.3), one cell, the \emph{gluing} cell, is kinked, with two tight constraints of different slopes at
each end, and every other cell has a single tight constraint at each of its ends inside the leg; the remaining clause is a
second-order condition in the angle, which only the billiard sees.
Lemma~\ref{lem:classcells} supplies the conditions on $T_G$ (its (ii) is the transversality, $\gamma'(e^*) = q/2 \ne 0$), and
\cite[Thm.~1(2)]{FPC} checks the rest: every point $G^*$ of \eqref{eq:rule} is a non-degenerate finite
point with nonzero second-order coefficient, so by \cite[Thm.~1(1)]{FPC} there is an $M$, computable from $G^*$ in rational
arithmetic, such that in every panel $m \ge M$ some angle $\alpha(m)$, an irrational multiple of $\pi$ for all large $m$, has
finitely many perpendicular beams, one family for each of the $K + \frac12(3 + a_1 + a_3 + \dots + a_n)$ cells of
Corollary~\ref{cor:classcount}, and $G = G^* + O(m^{-2})$ along these angles. No threshold uniform on the class is known. Of the
two explicit families of \cite[Thm.~A]{FPA}, at every $m$, one is the case $K = -1$, $n = 1$ of this, and the other converges to
the corners (Proposition~\ref{prop:corners}).

\section{\texorpdfstring{Scale $-1$ by renormalization}{Scale -1 by renormalization}}\label{sec:classification}

Section~\ref{sec:everyscale} classified the staying finite points on the bottom strip of every scale, $K = -1$ included. This section
adds two things at $K = -1$, both from a renormalization of $T_G$ along the continued fraction of $\vartheta$: below its top cells, the
leg is a scaled copy of the first-pair structure of a smaller leg (Proposition~\ref{prop:renorm}, which the parameter atlas
of \cite{TGIV} uses), and Theorem~\ref{thm:C}, which replaces the hypothesis that the cells stay by the weaker one that they are
in range. Lemma~\ref{thm:class}, the staying case, is the first step of Theorem~\ref{thm:C}'s proof; with Remark~\ref{rem:cwcf} it
also gives Theorem~1(i) at $K = -1$ again, which we note but do not need. What the section adds is that on scale $-1$ being in
range already forces the cells to stay (Theorem~\ref{thm:C}), the step that Theorem~1 leaves open for $K \ge 0$. 
The closing hits that Proposition~\ref{prop:renorm} carries along are not used below; they bound the growth of closing hits under
renormalization (\cite[Problem~2]{TGI}), and \cite{TGIV} uses the copy (S). Throughout the section $\frac14 < G < \frac12$, $e = 2G \in (\frac12, 1)$
and $\vartheta = 4(\frac12 - G) = 2 - 2e \in (0, 1)$. We work in the unfolded orbit (Definition~I.2.4), which has the cells and finite points of $T_G$
(Lemma~I.2.5). A \emph{cut point} is a launch $s$ at which some constraint is tight before closure: an $A$-graze
($t' = \pm1$) or an $O$-graze ($p = 0$). A cell is a component of the set of closing launches minus the cut points, since
the itinerary changes at every cut point (a graze at hit $\nu$ changes $\delta_\nu$ or the sign $g_\nu$). A \emph{first-pair
cut point} is one at which the tight constraint comes before the orbit closes or reaches level $2$, the choice of $\delta$ in
the step that reaches level $2$ excluded; for launches
whose cells stay (Definition~I.2.3) the two notions agree.

\subsection{The renormalization}
Every $\vartheta \in (0, 1)$ has a unique representation $\vartheta = [0; c_1, c_2 + \vartheta'']$, i.e.\
\[ \vartheta = \cfrac{1}{c_1 + \cfrac{1}{c_2 + \vartheta''}}, \qquad c_1, c_2 \ge 1, \quad 0 \le \vartheta'' < 1 \]
(for $\vartheta = 1/a$ it is $c_1 = a - 1$, $c_2 = 1$, $\vartheta'' = 0$). Put $Q_1 := c_1$, $Q_2 := c_1c_2 + 1$, $\zeta := 1 -
c_1\vartheta > 0$, and, when $\vartheta'' > 0$, $G'' := \frac12 - \vartheta''/4 \in (\frac14, \frac12)$, the point whose $\vartheta$ is $\vartheta''$. The
following is proved in Appendix~\ref{app:TG}.

\begin{proposition}\label{prop:renorm}
Let $\vartheta = [0; c_1, c_2 + \vartheta'']$ and let $\rho \in \{0, 1, 2, 3\}$, $\rho \equiv c_2 \pmod 4$.
\begin{enumerate}
\item[(R)] \emph{Rungs.} For $0 \le i < c_1$ the interval $(1 - (i+1)\vartheta, 1 - i\vartheta)$ is a cell; it stays and closes at
hit $4i + 2$.
\item[(S)] \emph{Copy.} If $\rho = 0$ and $\vartheta'' > 0$, the scaling $s'' \mapsto s = \zeta s''$ maps the first-pair cut points of $G''$ in $(0, 1)$ onto those of $G$ in $(0, \zeta)$, and for every other $s''$ the launches $s''$ at $G''$ and $s$
at $G$ have the same fate: both close without climbing, both climb, or neither closes nor climbs. In the first case they close
at hits, say, $2(j''_* + 1)$ and $2(j_* + 1)$, and
\[ j_* + 1 = Q_2(j''_* + 1) + Q_1\bigl(\lfloor s'' + (j''_* + 1)\vartheta'' \rfloor + 1\bigr). \]
In particular the cells of $G$ in $(0, \zeta)$ that do not climb are the images of the cells of $G''$ that do not
climb. \textup{(}The image of a climbing cell can split into several cells of $G$.\textup{)}
\item[(T)] \emph{Terminal pieces}, $s = \zeta s''$ with $0 < s'' < 1$:
  \begin{itemize}
  \item $\rho = 1$: $(0, (1 - \vartheta'')\zeta)$ is a cell, staying, closing at hit $2c_1(c_2 + 1) + 2$; if $\vartheta'' > 0$, every launch
  in $((1 - \vartheta'')\zeta, \zeta)$ climbs;
  \item $\rho = 2$, resp.\ $\rho = 3$: every launch in $(0, (1 - \vartheta''/2)\zeta)$, resp.\ $(0, (1 - \vartheta'')\zeta/2)$,
  climbs;
  \item $\rho = 0$, $\vartheta'' = 0$: no launch in $(0, \zeta)$ closes or climbs.
  \end{itemize}
\end{enumerate}
\end{proposition}

The rungs fill $[\zeta, 1)$, so (R) and (S) together say (Figure~\ref{fig:selfsim}) that while the even digits of $\vartheta$ are $\equiv 0
\pmod 4$ the leg is self-similar: $c_1$ rungs, then a copy of the first-pair structure of the leg (its cut points, the fate
of each launch, and the cells that do not climb) at the next point of the two-step Gauss orbit $\vartheta \mapsto \vartheta''$, scaled
into $(0, \zeta)$, and so on. (T) says how the self-similarity ends.
The proposition is one block of the renormalization of Section~II.3. The leg is the restriction of the
Aaronson--Keane partition $A(\Theta)$, $\Theta = \vartheta/(2 + \vartheta)$, to its window, each launch labelled by whether its
landing leaves the window (Lemma~\ref{lem:leg}); one step $\theta \mapsto \theta/(1 - 2\theta)$ of Ralston's chain emits the top
rung and arrives at $\theta = \{1/(2G)\}$, the first pair of Lemma~II.3.1. The map $\vartheta \mapsto \vartheta''$
is the block of $c_1$ such steps, a flip, $\lfloor c_2/4 \rfloor$ steps of the flipped window that emit nothing, and a flip back
(Lemma~\ref{lem:charts}, Figure~\ref{fig:block}). Each step of the flipped window lowers its parameter by $4$, which is why the residue of $c_2$
modulo $4$ decides: the block closes up exactly when $c_2 \equiv 0 \pmod 4$. So this section renormalizes along the chain of
Section~II.3, two digits of $\vartheta$ at a time, and Remark~\ref{rem:cwcf} compares the two digit expansions. The
cut points and fates are what the block carries to the launches; after a climb the orbit leaves the first pair, where no copy
is claimed, which is why a climbing cell may split. Figure~\ref{fig:zoom} shows the copy repeating along $\vartheta = [0; 1, 4, 1, 4,
\dots]$, and its absence at $\rho = 3$.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{fig4.pdf}
\caption{The self-similarity of Proposition~\ref{prop:renorm} at $G = \frac{45}{116}$, $\vartheta = \frac{13}{29} = [0; 2, 4, 2,
1]$, so $c_1 = 2$, $c_2 = 4$, $\vartheta'' = \frac13$. The leg (top) has $c_1 = 2$ rungs closing at hits $2$ and $6$; below them, in
$(0, \zeta)$, $\zeta = \frac3{29}$, is a copy of the leg of $G'' = \frac{5}{12}$ (bottom), whose three cells
close at hits $10, 6, 2$; their images close at hits $98, 62, 26$, as the formula in (S) gives. The leg has $c_1 + c_3 + 1 =
5$ cells (Lemma~\ref{thm:class}); cells computed exactly.}
\label{fig:selfsim}
\end{figure}

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{fig5.pdf}
\caption{The leg of $T_G$ over $(G, s)$, coloured by the closing hit $\ell$ on a logarithmic scale rescaled in each panel
(light: small $\ell$; dark orange dots, enlarged: not closed within $2 \cdot 10^5$ hits, under $1\%$ of the pixels of a
panel; floating point, at generic $G$). The colours are
qualitative: the scale is rescaled in each panel, so a colour does not mean the same $\ell$ in two panels. (a) Towards $G^* = 1 -
\frac{\sqrt2}2$, $\vartheta^* = [0; 1, 4, 1, 4, \dots]$: level $k$ is the box of level $k - 1$, the $G$ whose $\vartheta$ begins
with $k$ pairs $1, 4$, and the launches below the rungs. By Proposition~\ref{prop:renorm}(S) each level is a copy of the
first-pair structure at level $0$, under $\vartheta \mapsto \vartheta''$ and $s \mapsto s/\zeta$. (b) The same into $\vartheta =
[0; 1, 3, \dots]$ (dashed box in (a)), where $\rho = 3$ and there is no copy. Below the dashed black line $s = (1 - \vartheta'')\zeta/2$
every launch climbs, and its first climb is not an over-step (Appendix~\ref{app:TG}, after
Lemma~\ref{lem:climbs}); above it, up to the rung, the first pair is the walk of Proposition~\ref{prop:rho3}.}
\label{fig:zoom}
\end{figure}

\subsection{The class}

\begin{lemma}\label{thm:class}
Let $\frac14 < G < \frac12$. Then $G$ is a finite point of $T_G$ all of whose cells stay if and only if $\vartheta = 4(\frac12 -
G) \in \CF$, i.e.\ $\vartheta = [0; c_1, \dots, c_{2n}]$ with $n \ge 1$, $c_2, \dots, c_{2n-2} \equiv 0$ and $c_{2n} \equiv 1
\pmod 4$. In that case the leg has exactly $c_1 + c_3 + \dots + c_{2n-1} + 1$ cells, all in range.
\end{lemma}

The last digit may be $1$, so $[0; a] = [0; a - 1, 1] \in \CF$ for every $a \ge 2$. The representations $\vartheta = [0; c_1,
c_2 + \vartheta'']$, then the same for $\vartheta''$, and so on, read off the expansion two digits at a time, and for $\vartheta \in \CF$ they
reproduce the expansion in the definition, ending with $\vartheta'' = 0$ at the last pair.

\begin{proof}
\emph{$\vartheta \in \CF$.} Induction on $n$. If $n = 1$, then $\vartheta'' = 0$ and $\rho = 1$: (R) gives the $c_1$ rungs and (T) the
single cell $(0, \zeta)$, all staying. If $n > 1$, then $c_2 \equiv 0 \pmod 4$ and $\vartheta'' = [0; c_3, \dots, c_{2n}] \in
\CF$, $0 < \vartheta'' < 1$; by induction $G''$ is a finite point with $c_3 + \dots + c_{2n-1} + 1$ cells, all staying, and by (S)
their images are the cells of $G$ in $(0, \zeta)$. With the $c_1$ rungs this gives $c_1 + c_3 + \dots + c_{2n-1} + 1$
staying cells covering $(0, 1)$ up to finitely many points. They are in range by Lemma~\ref{lem:stay}.

\emph{$\vartheta \notin \CF$.} Suppose first $\vartheta$ is rational. Pass from $\vartheta$ to $\vartheta''$ while $\rho = 0$ and $\vartheta'' > 0$; as
the continued fraction is finite this stops, at a level $\vartheta_k = [0; c, c' + t_k]$, and since $\vartheta \notin \CF$ the stop
is not ($c' \equiv 1$, $t_k = 0$). So one of: \textbf{(a1)} $c' \equiv 1$, $t_k > 0$; \textbf{(a2)} $c' \equiv 2$ or $3$;
\textbf{(b)} $c' \equiv 0$, $t_k = 0$. In each case (T) gives an interval of launches at level $k$ that climb, or that never
close. By (S), applied $k$ times, its image under the composite scaling, minus a countable set, is a set of positive measure
of launches of $G$ that climb or never close. So $G$ is not a finite point with all cells staying. If $\vartheta$ is irrational
the same argument applies when some even digit is $\not\equiv 0 \pmod 4$; if every even digit is $\equiv 0$, (R) at every
level gives infinitely many cells.
\end{proof}

Lemma~\ref{thm:class} and Remark~\ref{rem:cwcf} give Theorem~1(i) at $K = -1$ again: an irrational $G$ satisfies neither side, and
for rational $G$ the remark translates one side into the other. In the digits of $\xi = [1; a_1, \dots, a_n]$ the number of cells is $(a_1 + a_3 + \dots + a_n + 1)/2$, as Corollary~\ref{cor:classcount}
says at $K = -1$:
by the map of Remark~\ref{rem:cwcf} the odd places of the odd-length expansion of $\vartheta$ carry $\frac{a_1 + 1}2,
\frac{a_3}2, \dots, \frac{a_n}2$, and the passage to even length, by merging or splitting the last digit, lowers their sum by
one.

\begin{remark}\label{rem:countnt}
Let $G$ be irrational, with $\vartheta = [0; c_1, c_2, \dots]$, $c_2, \dots, c_{2k-2} \equiv 0$ and $c_{2k} \equiv 1 \pmod 4$ for
some $k \ge 1$. Then the chain of Proposition~\ref{prop:renorm} runs $k$ levels, and the first-pair cut points cut the leg into
finitely many intervals: the $c_1 + c_3 + \dots + c_{2k-1}$ rungs of the levels, one staying cell, and one interval of launches
that climb, all with one itinerary up to the climb \textup{(}(R), (T) with $\rho = 1$, carried up by (S)\textup{)}. So the first
pair of levels is finite there, and $G$ fails to be a finite point at a single interval, the one that leaves the first pair;
by \cite[Theorem~1]{TGI} it is not a finite point at all.
\end{remark}

\subsection{\texorpdfstring{In range on $(\frac14, \frac12)$}{In range on (1/4, 1/2)}}

Lemma~\ref{thm:class} assumes that the cells stay in the first pair of levels. On $(\frac14, \frac12)$ the weaker and
natural hypothesis that they are in range suffices:

\begin{theorem}\label{thm:C}
Let $\frac14 < G < \frac12$. Then $G$ is a finite point of $T_G$ all of whose cells are in range if and only if $\vartheta \in
\CF$.
\end{theorem}

The direction ``if'' is Lemma~\ref{thm:class}. For ``only if'', a launch leaves the first
pair by a climb; on $[\frac13, \frac12)$ every first climb is an over-step, and on $(\frac14, \frac13)$ a first climb is an
over-step exactly when its landing lies in a zone that the chain carries along (Lemmas~\ref{lem:overstep} and~\ref{lem:zone}).
If the renormalization of Lemma~\ref{thm:class} never stops, $G$ has infinitely many cells; where it stops, it produces a set
of positive measure of launches that never close or that climb by over-steps, except when $c_2 \equiv 3 \pmod 4$ at the first level. There the climbs are not over-steps;
a finite point is rational (Theorem~I.4.6), and the parity of its denominator excludes it
(Proposition~\ref{prop:rho3}). The proof is in Appendix~\ref{app:TG}. Finite points that are not in range do occur on
$(\frac14, \frac12)$ (Section~\ref{sec:rest}).

The same parity, with a walk of the same kind, rules out the points above $\frac12$ (Proposition~I.4.7).

\section{The rest of the line}\label{sec:rest}

This section reports what we have measured outside the theorems. Nothing in it is used elsewhere in the paper.

\emph{The census.} Table~\ref{tab:coverage} sorts by region the $154$ finite points of denominator at most $128$, all of them: the
census of Section~I.6 is complete in that range, every other candidate being certified non-finite there by
Lemma~I.6.1.

\begin{table}[htbp]
\centering\small
\begin{tabular}{lrl}
region & finite points & covered by \\ \hline
points of \eqref{eq:rule}, $K = -1, 0, 1, 2$ & $57 + 7 + 2 + 1 = 67$ & Theorem~1 \\
corners $\xi = J(J + 1)$ & $7$ & Proposition~\ref{prop:corners} \\
the door $(\frac16, \frac14)$ & $38$ & --- \\
upper strips, $K = 1, 2, 3, 5$ & $10 + 1 + 1 + 1 = 13$ & --- \\
not in range, $(\frac14, \frac12)$ & $29$ & --- \\ \hline
all & $154$ & $74$ covered
\end{tabular}
\caption{The finite points with denominator at most $128$, by region; the list is complete. None lies on a bottom strip off the rule
\eqref{eq:rule} with $K \ge 0$; those (one room up) first appear at larger denominators, below.}
\label{tab:coverage}
\end{table}

\emph{Not in range.} With denominator at most $60$ there are five finite points of $T_G$ in $(\frac14, \frac12)$ that are not in
range, $\frac{15}{52}$, $\frac{19}{56}$, $\frac{19}{52}$, $\frac{13}{32}$, $\frac{19}{44}$, each with a climbing cell whose first
climb is an over-step. The renormalization behind Theorem~2 does not carry them. Their \emph{predicted towers} are the points $G$ whose $G''$ is one of the
five, with $c_2 \equiv 0 \pmod 4$, at which Proposition~\ref{prop:renorm}(S) would copy the five's cells; none of the $140$ such points we tested has
the predicted cells within our step caps, and at $106$ of them the mismatch does not depend on the caps.

\emph{Beyond the bottom strips.} Theorem~1 classifies the bottom strip of every scale, for the finite points whose cells stay at
the scale, and for $K \ge 0$ empties the middle strip at every level. Three kinds of finite points lie outside it. On $(\frac16, \frac14)$, the part
of scale $0$ where $3G > \frac12$ and \cite[Theorem~1(iii)]{TGII} does not apply, an orbit passes between the two rooms through a door, and the
finite points form a further class, which we leave to a sequel. The upper strips of the scales $K \ge 1$ carry finite points that
stay at the scale ($21$, $12$ and $8$ with denominator at most $500$ for $K = 1, 2, 3$). And every bottom strip we examined
carries finite points one room up: in range, but with cells reaching level $K + 3$ or $K + 4$, so outside Theorem~1(i). With
denominator at most $300$, $400$, $500$ an exact search (every launch interval followed in rational arithmetic, step cap $3q +
40$) certifies $11$, $5$, $2$
of them for $K = 0, 1, 2$, against $25$, $13$, $8$ points of the class \eqref{eq:rule}; unlike the counts of Table~\ref{tab:coverage}, these
are lower bounds.
Unlike the rule \eqref{eq:rule}, which reads only $\theta_0 = \xi - c_K$, finiteness one room up depends on the scale. At $\xi =
c_K + \theta_0$, $K = 0, \dots, 5$, the point is finite for $\theta_0 = [0; 4, 3]$ at $K = 0, 1, 2, 3$ ($G = \frac{13}{136},
\frac{13}{292}, \frac{13}{500}, \frac{13}{760}$), for $[0; 2, 1, 1, 2]$ at $K \le 4$, for $[0; 1, 2, 1, 3]$ at $K \le 2$, for $[0;
2, 7]$ at $K = 0, 1, 3$, for $[0; 2, 5]$ at $K = 1, 4$ and for $[0; 2, 3]$ at $K = 2$ only; at each of the other scales $K \le 5$
an interval of launches never closes, its orbit drifting off at a bounded level (Lemma~I.6.1; Problem~1).

\section{Open problems}\label{sec:open}

\smallskip\noindent\textbf{Problem 1.} \emph{One room up.} Classify the finite points on the bottom strips whose cells reach levels
$K + 3$ and $K + 4$. Unlike \eqref{eq:rule}, their rule cannot read $\theta_0 = \xi - c_K$ alone (Section~\ref{sec:rest}): for
which $K$ is $\xi = c_K + \theta_0$ a finite point one room up? Is this set of scales finite for every $\theta_0$? It need not be
an initial segment ($[0; 2, 5]$: $K = 1, 4$). Is there a normal form one room up, as
Theorem~II.4.2 is for the rooms below? Classify the
upper strips of the scales $K \ge 1$, where the orbit is a genuine ping-pong between the involution $\Phi$ and $u \mapsto 1 - u$.
On their part $(K + 1)(K + 3) < \xi < (K + 2)^2$ there are no finite points when $K \not\equiv 1 \pmod 3$, and none on an
explicit union of intervals when $K \equiv 1 \pmod 3$ \cite[Cor.~1]{TGV}; so for $K \not\equiv 1 \pmod 3$ the finite points of
the upper strip reported in Section~\ref{sec:rest} lie in $(K + 1)(K + 2) < \xi \le (K + 1)(K + 3)$.
\smallskip\noindent\textbf{Problem 2.} \emph{Over-steps.} Classify the finite points of scale $-1$ that are not in range. Their
denominators are divisible by $4$, but the renormalization behind Theorem~2 does not carry them: at none of the $140$ predicted
towers of Section~\ref{sec:rest} does the copy (S) reproduce their cells. Is a finite point that is not in range ever the $G''$ of
a finite point with $c_2 \equiv 0 \pmod 4$?
\smallskip\noindent\textbf{Problem 3.} \emph{The door.} Classify the finite points on $(\frac16, \frac14)$, the part of scale $0$ where $3G > \frac12$ and
\cite[Theorem~1(iii)]{TGII} does not apply: there an orbit passes between the two rooms through a door (Section~\ref{sec:rest}).
\smallskip\noindent The problems on the kinks and on bounds for the closing hits are posed in Section~I.6.

\appendix
\section{\texorpdfstring{Scale $-1$ through Ralston's chain}{Scale -1 through Ralston's chain}}\label{app:TG}

This appendix proves Proposition~\ref{prop:renorm} and Theorem~\ref{thm:C} from Section~II.3: the renormalization of
scale $-1$ is a block of Ralston's chain. Throughout, $\frac14 < G < \frac12$
unless said otherwise, $\vartheta = 2 - 4G \in (0, 1)$ and $\theta := \{1/(2G)\} = 1/(2G) - 1 = \vartheta/(2 - \vartheta)$;
every statement about starts or launches holds off a countable set.

\subsection{Displacements}
Recall from Section~\ref{sec:fromI} the \emph{displacement} $(\tau, p)$ of a start $u_0$ with $\tau = \tau_\theta(u_0) < \infty$
at an unreduced $\theta$: $p = p_\theta(u_0)$ is the integer with $u_0 + (\tau - 1)\theta - p \in (0, \frac12]$, the lift of the
last point, as in Lemma~II.3.2. It is constant on each cell, since there the last point $u_{\tau - 1}$ moves
continuously and meets no cut.

These displacements change along Ralston's chain by \cite[Lemma~5.3]{AK26} (which writes $\ell$ for $p$): (P)
$p_{\theta + n} = p_\theta + n(\tau - 1)$; a start of the rung of \cite[Lemma~2.1\textup{(R2)}]{AK26} has displacement
$(2, 1)$; (D) if $v$ has displacement $(\tau, p)$ at $\theta$, then $1 - v$ has $(\tau, \tau - p)$ at $1 - \theta$; (R2) if $v \in
[2\theta, 1)$ and $v'$ has displacement $(\tau', p')$ at the unreduced $\theta' = \theta/(1 - 2\theta)$, then $v$ has $(\tau' + 2p',
p')$ at $\theta$.

\subsection{Labelled windows}
For $\theta > 0$ let $\mathsf L(\theta)$ be the restriction of $A(\theta)$ to the window $W(\theta)$, each returning start $v$
\emph{labelled} \emph{fold} if $\Psi_\theta(v) \in W(\theta)$ and \emph{climb} if not; and let $\mathsf L^*(\theta)$ be the
restriction of $A(\theta)$ to $W^c(\theta)$, with $v$ labelled \emph{fold} if $\Psi_\theta(v) \in W^c(\theta)$ and \emph{climb}
if not. The \emph{cut points} of either are the starts that meet a cut of $A(\theta)$ and the starts with $\Psi_\theta(v) = 1 -
\theta$. (For $\theta \ge 1$, $W(\theta)$ is empty up to a point, and $\mathsf L^*(\theta)$ is $A(\theta) = A(\{\theta\})$ with
every returning start labelled fold.)

\begin{lemma}\label{lem:chain}
\begin{enumerate}
\item[(R2)] Let $0 < \theta < \frac12$. The map $v \mapsto v'$ of \cite[Lemma~2.1]{AK26} carries the restrictions of
$\mathsf L(\theta)$ and $\mathsf L^*(\theta)$ to $[2\theta, 1)$ onto $\mathsf L(\theta')$ and $\mathsf L^*(\theta')$, $\theta' =
\theta/(1 - 2\theta)$ not reduced: cells onto cells, labels onto labels, cut points onto cut points, and the non-returning set
onto the non-returning set. The rung $[0, 2\theta)$ is one cell, on which $\Psi_\theta(v) = 2\theta - v$; if $\theta \le \frac13$
it lies in $W(\theta)$, and all its starts are labelled fold in $\mathsf L(\theta)$.
\item[(D)] The map $v \mapsto 1 - v$ carries $\mathsf L(\theta)$ onto $\mathsf L^*(1 - \theta)$, and $\mathsf L^*(\theta)$ onto
$\mathsf L(1 - \theta)$, in the same sense.
\end{enumerate}
\end{lemma}

\begin{proof}
The cells and the non-returning sets correspond by \cite[Lemma~2.1]{AK26}, the windows by \cite[Lemma~4.1]{AK26}. Both maps are
affine and carry the cell of $v$ onto the cell of its image, and $\Psi$ is the reflection of each cell in its centre
(\cite[Corollary~6.2]{AK26}); so $\Psi_{\theta'}(v') = (\Psi_\theta(v))'$, and $\Psi_{1 - \theta}(1 - v) = 1 - \Psi_\theta(v)$.
With the windows this carries the labels and the cut points $\Psi = 1 - \theta$. The rung is one cell, with $\tau = 2$, and its
centre is $\theta$; if $\theta \le \frac13$, then $2\theta \le 1 - \theta$, so the rung and its image under $\Psi$ lie in
$W(\theta)$.
\end{proof}

For $t > 0$ put $\Theta(t) := t/(2 + t) \in (0, 1)$. We read $\mathsf L(\Theta(t))$ in the \emph{chart} $v = 2(1 - s)/(2 + t)$,
which maps $s \in (0, 1)$ onto the interior of $W(\Theta(t)) = [0, 2/(2 + t)]$, and $\mathsf L^*(\theta)$, $0 < \theta \le 1$,
in the chart $v = 1 - \theta + \theta s$, which maps $s \in (0, 1)$ onto $W^c(\theta)$.

\begin{lemma}\label{lem:leg}
Read $\mathsf L(\Theta(\vartheta))$ in its chart. A launch $s \in (0, 1)$ of $T_G$ closes without climbing, climbs, or neither
closes nor climbs, according as its start is labelled fold, is labelled climb, or does not return; the first-pair cut points of
$G$ are the cut points of $\mathsf L(\Theta(\vartheta))$; and a launch that closes without climbing closes at hit $2(\tau - p)$,
where $(\tau, p)$ is the displacement of its start at $\Theta(\vartheta)$.
\end{lemma}

\begin{proof}
Put $\Theta := \Theta(\vartheta) < \frac13$; then $\Theta/(1 - 2\Theta) = \vartheta/(2 - \vartheta) = \theta$. The rung $[0, 2\Theta)$
is $s \in (1 - \vartheta, 1)$. There the launch phase $x_0 = (s + 1 - 2G)/2$ is at least $G$ and $s < 4G$, so the launch folds
at once (Lemma~II.3.1(iv)), its orbit reaches the fold at step $1$, and it closes at hit $2$
(Lemma~I.2.5); by Lemma~\ref{lem:chain} and \cite[Lemma~5.3]{AK26} the rung is one cell, labelled fold, with displacement
$(2, 1)$, and $2(2 - 1) = 2$. On the rest, the map of \cite[Lemma~2.1(R2)]{AK26} is
\[ v' = \frac{v - 2\Theta}{1 - 2\Theta} = \frac{2(1 - \vartheta - s)}{2 - \vartheta} = 1 - \theta - s(1 + \theta) = 1 -
\frac{x_0}G, \]
the start of the launch in Lemma~II.3.1(iv), whose phase $x_0$ lies in $(\frac12 - G, G)$ for $s \in (0, 1 -
\vartheta)$. By Lemma~II.3.1(iv), (v) these launches follow the walk of $A(\theta)$ from $v' \in W(\theta)$, their
itineraries up to the stop partition them as $A(\theta)$ on $W(\theta)$ refined by the exit cut (for the starts that never
return, the proof of (v) applies verbatim to every finite stretch), they never stop if $\tau =
\infty$, and they climb if and only if $u_{\tau - 1} > 1 - 1/(4G)$, i.e.\ $\Psi_\theta(v') = 2u_{\tau - 1} > 2 - 1/(2G) = 1 -
\theta$, i.e.\ $v'$ is labelled climb in $\mathsf L(\theta)$; the exit cut is the cut point $\Psi_\theta(v') = 1 - \theta$. By
Lemma~\ref{lem:chain}(R2) this is the restriction of $\mathsf L(\Theta)$ to $[2\Theta, 1)$. A launch that closes reaches its
landing after $N$ steps of $F$, i.e.\ $2N$ steps of $T_G$, and the next step reaches the fold
(Lemma~II.3.1(i)), so it closes at hit $2N + 2$. By Lemma~II.3.2 and \cite[Lemma~5.3(P)]{AK26}, $N =
p_{1 + \theta} = p + \tau - 1$ for the displacement $(\tau, p)$ of $v'$ at $\theta$, which by \cite[Lemma~5.3(R2)]{AK26} is $(\tau
+ 2p, p)$ at $\Theta$; and $2N + 2 = 2((\tau + 2p) - p)$.
\end{proof}

\begin{lemma}[Charts]\label{lem:charts}
Read every labelled window in its chart.
\begin{enumerate}
\item[(a)] If $0 < t < 1$, the rung of $\mathsf L(\Theta(t))$ is $s \in (1 - t, 1)$, a cell labelled fold, and
Lemma~\ref{lem:chain}(R2) carries the rest onto $\mathsf L(\Theta(t_1))$, $t_1 = t/(1 - t)$, by $s = (1 - t)s_1$.
\item[(b)] If $t \ge 2$, Lemma~\ref{lem:chain}(D) carries $\mathsf L(\Theta(t))$ onto $\mathsf L^*(2/(2 + t))$, with the same $s$.
\item[(c)] If $t \ge 4$, Lemma~\ref{lem:chain}(R2) carries $\mathsf L^*(2/(2 + t))$ onto $\mathsf L^*(2/(t - 2))$, with the same
$s$; it emits nothing, the rung lying in $W$.
\item[(d)] If $0 < t < 2$, Lemma~\ref{lem:chain}(D) carries $\mathsf L^*(2/(2 + t))$ onto $\mathsf L(\Theta(t))$, with the same $s$.
\end{enumerate}
Displacements change by \cite[Lemma~5.3]{AK26}: \textup{(R2)} in \textup{(a)} and \textup{(c)}, \textup{(D)} in \textup{(b)} and \textup{(d)}.
\end{lemma}

\begin{proof}
(a) $\Theta(t) < \frac13$; $v < 2\Theta(t)$ is $s > 1 - t$; and $(v - 2\Theta(t))/(1 - 2\Theta(t)) = 2(1 - t - s)/(2 - t)$, which
is $2(1 - s_1)/(2 + t_1)$ for $s = (1 - t)s_1$, as $2 + t_1 = (2 - t)/(1 - t)$; finally $\Theta(t)/(1 - 2\Theta(t)) = t/(2 - t)
= \Theta(t_1)$. (b) $1 - \Theta(t) = 2/(2 + t) =: \tilde\theta$ and $1 - 2(1 - s)/(2 + t) = 1 - \tilde\theta + \tilde\theta s$.
(c) $\tilde\theta = 2/(2 + t) \le \frac13$, so the rung lies in $W(\tilde\theta)$ and meets no start; $\tilde\theta' = 2/(t -
2)$, and $(1 - 3\tilde\theta + \tilde\theta s)/(1 - 2\tilde\theta) = 1 - \tilde\theta' + \tilde\theta' s$. (d) $1 - (1 -
\tilde\theta + \tilde\theta s) = \tilde\theta(1 - s) = 2(1 - s)/(2 + t)$.
\end{proof}

In the parameter $t$ of $\mathsf L^*(2/(2 + t))$, a step (c) is $t \mapsto t - 4$; this is where $c_2 \bmod 4$ comes from.
Figure~\ref{fig:block} shows the block.
\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{fig_block.pdf}
\caption{One block of the renormalization, $\vartheta = [0; c_1, c_2 + \vartheta'']$ (Lemma~\ref{lem:charts}, proof of
Proposition~\ref{prop:renorm}). Each box is a labelled window read in its chart, with its parameter $t$; blue: the window $W$,
orange: its complement $W^c$. Step (a), $c_1$ times, emits a rung, a cell of the leg. The flip (b) passes to $W^c$; step (c),
$\lfloor c_2/4 \rfloor$ times, lowers $t$ by $4$ and emits nothing, so the block ends at $t = \rho + \vartheta''$,
$\rho \equiv c_2 \pmod 4$. The four ends are the cases of Proposition~\ref{prop:renorm}: the copy (S), or a terminal piece (T).
For $c_2 = 1$ there is no flip (dashed). Right: the parameters at $\vartheta = \frac{13}{29}$, the point of
Figure~\ref{fig:selfsim}.}
\label{fig:block}
\end{figure}

\begin{lemma}[Fold lift]\label{lem:foldlift}
Let a start of $\mathsf L(\Theta(t))$, read in its chart at $s$, be labelled fold, with displacement $(\tau, p)$, and put $m :=
\tau - p$. Then $2p = \lfloor s + mt \rfloor + 1$.
\end{lemma}

\begin{proof}
Put $\Theta = \Theta(t)$. The start is $u_0 = 1 - v/2 = 1 - (1 - s)/(2 + t)$, and its last point $u_0 + (\tau - 1)\Theta - p$
lies in $(0, (1 - \Theta)/2] = (0, 1/(2 + t)]$, since $\Psi_\Theta(v)$, twice the last point, lies in $W(\Theta)$. Adding
$\Theta$ and multiplying by $2 + t$, with $(2 + t)u_0 = 1 + t + s$ and $(2 + t)(\tau\Theta - p) = \tau t - (2 + t)p = mt - 2p$:
$1 + t + s + mt - 2p \in (t, 1 + t]$, i.e.\ $2p \in [s + mt, s + mt + 1)$.
\end{proof}

\subsection{\texorpdfstring{Proof of Proposition~\ref{prop:renorm}}{Proof of the renormalization}}
Let $\vartheta = [0; c_1, c_2 + \vartheta'']$, put $t_0 := \vartheta$ and $t_{k+1} := t_k/(1 - t_k)$, so $1/t_k = 1/\vartheta - k
= c_1 - k + 1/(c_2 + \vartheta'')$: $t_k < 1$ for $k < c_1$, $t_{c_1} = c_2 + \vartheta''$, and $(1 - t_0)\cdots(1 - t_{k-1}) =
t_0/t_k = 1 - k\vartheta$. We read $T_G$ through Lemma~\ref{lem:leg}, in the chart of $\mathsf L(\Theta(\vartheta))$.

\emph{(R).} By Lemma~\ref{lem:charts}(a), applied $c_1$ times, the $k$-th application ($0 \le k < c_1$) emits the rung $s_k \in
(1 - t_k, 1)$ of $\mathsf L(\Theta(t_k))$, read at $s = (1 - k\vartheta)s_k$; as $(1 - k\vartheta)t_k = \vartheta$, this is $s
\in (1 - (k + 1)\vartheta, 1 - k\vartheta)$. It is a cell labelled fold, so it stays; its displacement $(2, 1)$ at
$\Theta(t_k)$ is $(2 + 2k, 1)$ at $\Theta(\vartheta)$ by \cite[Lemma~5.3(R2)]{AK26}, and it closes at hit $2(2 + 2k - 1) = 4k +
2$. What remains, $s \in (0, \zeta)$, is $\mathsf L(\Theta(c_2 + \vartheta''))$ read at $s = \zeta s_1$.

\emph{The block.} If $c_2 \ge 2$, Lemma~\ref{lem:charts}(b) and then (c), applied $\lfloor c_2/4 \rfloor =: k$ times (before
the step $j$, $0 \le j < k$, $t = c_2 - 4j + \vartheta'' \ge 4$), carry this to $\mathsf L^*(2/(2 + \rho + \vartheta''))$, with the same $s_1$.
A displacement $(\tau_1, p_1)$ there is, after the inverse of these steps, with $m_1 := \tau_1 - p_1$,
\begin{align*} &(\tau_1 + 2kp_1,\ m_1 + 2kp_1) && \text{at}\ \Theta(c_2 + \vartheta''), \\
&(\tau_1 + 2kp_1 + 2c_1(m_1 + 2kp_1),\ m_1 + 2kp_1) && \text{at}\ \Theta(\vartheta), \end{align*}
by \cite[Lemma~5.3]{AK26}: (R2) $k$ times, then (D), then (R2) $c_1$ times; so $\tau - p = p_1 + 2c_1(m_1 + 2kp_1)$ at
$\Theta(\vartheta)$.

\emph{(S).} Let $\rho = 0$ and $\vartheta'' > 0$. Lemma~\ref{lem:charts}(d) carries $\mathsf L^*(2/(2 + \vartheta''))$ onto
$\mathsf L(\Theta(\vartheta''))$ with the same $s_1$, which by Lemma~\ref{lem:leg} is the leg of $G''$ read at $s'' = s_1$.
So $s = \zeta s''$ carries the cut points, the fates and the cells that do not climb, which are the claims of (S) up to the
closing hits. If $s''$ closes at hit $2(j''_* + 1)$, its start has a displacement $(\tau'', p'')$ at $\Theta(\vartheta'')$ with
$\tau'' - p'' = j''_* + 1$, it is $(\tau_1, p_1) = (\tau'', j''_* + 1)$ at $\mathsf L^*(2/(2 + \vartheta''))$ (\cite[Lemma~5.3(D)]{AK26}), so $m_1 =
p''$, and the block gives $\tau - p = (j''_* + 1)(1 + c_1c_2) + 2c_1p''$ at $\Theta(\vartheta)$ ($c_2 = 4k$). By Lemma~\ref{lem:foldlift} at $\Theta(\vartheta'')$, $2p'' =
\lfloor s'' + (j''_* + 1)\vartheta'' \rfloor + 1$, and $Q_2 = 1 + c_1c_2$, $Q_1 = c_1$ give the formula.

\emph{(T).} \emph{$\rho = 0$, $\vartheta'' = 0$:} the block ends at $\mathsf L^*(1)$, where $W^c(1)$ is everything and $A(1) =
A(0)$; at rotation $0$ every walk has $S_n = n$, so no launch in $(0, \zeta)$ closes or climbs. \emph{$\rho = 1$:} if $c_2 = 1$
the chart is already $\mathsf L(\Theta(1 + \vartheta''))$; otherwise Lemma~\ref{lem:charts}(d) carries the end of the block,
$\mathsf L^*(2/(3 + \vartheta''))$, onto it. As $\Theta := \Theta(1 + \vartheta'') \in [\frac13, \frac12)$, the window $[0, 1 -
\Theta]$ lies in the rung $[0, 2\Theta)$, one cell with $\Psi(v) = 2\Theta - v$; a start is labelled fold if and only if $v \ge
3\Theta - 1 = 2\vartheta''/(3 + \vartheta'')$, i.e.\ $s_1 \le 1 - \vartheta''$. So $(0, (1 - \vartheta'')\zeta)$ is one cell,
staying, and the rest of $(0, \zeta)$ climbs. Its displacement $(2, 1)$ is $(2, 1)$ at the end of the block (\cite[Lemma~5.3(D)]{AK26}), so
$\tau - p = 1 + 2c_1(1 + 2k) = 1 + c_1(c_2 + 1)$ (for $c_2 = 1$ directly: $(2 + 2c_1, 1)$), so it closes at hit $2c_1(c_2 + 1) + 2$.
\emph{$\rho = 2, 3$:} the block ends at $\mathsf L^*(\tilde\theta)$, $\tilde\theta = 2/(2 + \rho + \vartheta'') \in (\frac13,
\frac12]$. The starts $v \in (1 - \tilde\theta, 2\tilde\theta)$ lie in the cell $[0, 2\tilde\theta)$ (the rung; all of $[0, 1)$,
with $\tau = 2$, if $\tilde\theta = \frac12$), where $\Psi(v) = 2\tilde\theta - v \in (0, 3\tilde\theta - 1) \subset
W(\tilde\theta)$: they are labelled climb. In the chart this is $s_1 < 3 - 1/\tilde\theta = 2 - \frac{\rho + \vartheta''}2$,
i.e.\ $s_1 < 1 - \frac{\vartheta''}2$ for $\rho = 2$ and $s_1 < \frac{1 - \vartheta''}2$ for $\rho = 3$. \qed

\subsection{Climbs and the in-range classification}
\begin{lemma}\label{lem:overstep}
Let a launch $s \in (0, 1 - \vartheta)$, off the first-pair cut points, climb, and let $v' = 1 - \theta - s(1 + \theta)$ be its
start in $A(\theta)$ \textup{(}Lemma~\ref{lem:leg}\textup{)}. The step after the climb has $\delta = 1$ if $\Psi_\theta(v') < 2 -
2\theta$, and $\delta = 0$ otherwise. In particular, if $G \ge \frac13$ every first climb is an over-step. If $G < \frac13$, then
$c_1 = 1$, $\tilde\theta := 1 - \theta < \frac12$, and the first climb is an over-step if and only if $\Psi_{\tilde\theta}(1 -
v')$ lies in $Z(\tilde\theta) := (1 - 2\tilde\theta, 1 - \tilde\theta)$.
\end{lemma}

\begin{proof}
By Lemma~II.3.1(iii), (iv) the launch climbs from its landing state $(0, y)$, at height $0$ and phase $x \in
(\frac12 + G, 1)$, with $(x - 1 + G)/G = \Psi_\theta(v')$. In Definition~I.2.1 the step from $(0, y)$, $y = x - \frac12 +
G$, has $n = \lfloor x \rfloor = 0$ and gives $(1, y_1)$ with $y_1 = x - \frac12 - G > 0$; the next step has $n' = \lfloor y_1 - 2G +
\frac12 \rfloor = \lfloor x - 3G \rfloor$, which is $-1$ if $x < 3G$ and $0$ otherwise, since $x - 3G \in (\frac12 - 2G, 1 - 3G)
\subset (-\frac12, \frac14)$. Its offset is $\delta = -\sgn y_1\,(n' - n) = -n'$ (Lemma~I.2.5). And $x < 3G$ if and
only if $\Psi_\theta(v') < 4 - 1/G = 2 - 2\theta$, as $1/G = 2 + 2\theta$. If $G \ge \frac13$, then $\theta \le \frac12$ and
$\Psi_\theta < 1 \le 2 - 2\theta$. If $G < \frac13$, then $\vartheta > \frac23$, so $c_1 = 1$, and $\theta > \frac12$; a climb
has $\Psi_\theta(v') \in (1 - \theta, 1)$, and $\Psi_{\tilde\theta}(1 - v') = 1 - \Psi_\theta(v')$ (proof of
Lemma~\ref{lem:chain}), so the condition reads $\Psi_{\tilde\theta}(1 - v') \in (2\theta - 1, \theta) = Z(\tilde\theta)$.
\end{proof}

\begin{lemma}[The over-step zone]\label{lem:zone}
Let $0 < \theta \le \frac13$. If $\theta \le \frac14$, the map $v \mapsto v'$ of \cite[Lemma~2.1\textup{(R2)}]{AK26} carries
$Z(\theta)$ onto $Z(\theta')$. If $\frac14 < \theta \le \frac13$, it carries $Z(\theta) \cap [2\theta, 1)$ onto $W(\theta')$, up to
an end point.
\end{lemma}

\begin{proof}
The map is increasing and affine, and sends $1 - \theta$ to $1 - \theta'$ (proof of \cite[Lemma~4.1]{AK26}). If $\theta \le
\frac14$, then $1 - 2\theta \ge 2\theta$, and $1 - 2\theta$ goes to $(1 - 4\theta)/(1 - 2\theta) = 1 - 2\theta'$. If $\theta >
\frac14$, then $Z(\theta) \cap [2\theta, 1) = [2\theta, 1 - \theta)$, and $2\theta$ goes to $0$.
\end{proof}

\begin{lemma}\label{lem:climbs}
Let $\frac14 < G < \frac13$, $\vartheta = [0; 1, c_2 + \vartheta'']$, $\rho \equiv c_2 \pmod 4$, and consider launches off
the first-pair cut points.
\begin{enumerate}
\item If $\rho = 0$ and $\vartheta'' > 0$, every first climb is an over-step.
\item If $\rho = 1$ and $\vartheta'' > 0$, every launch in $((1 - \vartheta'')\zeta, \zeta)$ climbs by an over-step.
\item If $\rho = 2$, every launch in $(0, (1 - \vartheta'')\zeta)$ climbs by an over-step.
\end{enumerate}
\end{lemma}

\begin{proof}
Here $c_1 = 1$ and $\theta = \Theta(c_2 + \vartheta'')$, so $\tilde\theta = 1 - \theta = 2/(2 + c_2 + \vartheta'')$, and by
Lemma~\ref{lem:charts}(b) the launches of $(0, \zeta)$ are the starts of $\mathsf L^*(\tilde\theta)$; the rungs $(\zeta, 1)$ do
not climb, by (R). By Lemma~\ref{lem:overstep} a launch of $(0, \zeta)$ climbs by an over-step if and only if its start $\tilde
v$ in $\mathsf L^*(\tilde\theta)$ is labelled climb, i.e.\ $\Psi_{\tilde\theta}(\tilde v) \in W(\tilde\theta)$, and
$\Psi_{\tilde\theta}(\tilde v) \in Z(\tilde\theta)$. Follow the steps (c) of the block, at $\tilde\theta_j := 2/(2 + c_2 - 4j +
\vartheta'')$, $0 \le j < k = \lfloor c_2/4 \rfloor$: every start, and with it $\Psi$ of it, which lies in the same cell, stays in
$[2\tilde\theta_j, 1)$, since the rung lies in $W(\tilde\theta_j)$; and $\tilde\theta_j \le \frac14$ if and only if $c_2 - 4j +
\vartheta'' \ge 6$. By Lemma~\ref{lem:chain} and Lemma~\ref{lem:zone}:

(i), (ii) For $\rho \in \{0, 1\}$, $\tilde\theta_j \le \frac14$ for $j \le k - 2$, and $\tilde\theta_{k-1} = 2/(6 + \rho +
\vartheta'') \in (\frac14, \frac13]$ ($k \ge 1$, as $c_2 = 1$ would give $\theta < \frac12$). So $\Psi_{\tilde\theta}(\tilde
v) \in Z(\tilde\theta)$ if and only if the image of $\tilde v$ at the end of the block, in $\mathsf L^*(2/(2 + \rho +
\vartheta''))$, has $\Psi$ in $W$, i.e.\ is labelled climb; and so is every start that climbs. Hence every climb from $(0,
\zeta)$ is an over-step; for $\rho = 1$ the launches of $((1 - \vartheta'')\zeta, \zeta)$ climb by (T).

(iii) For $\rho = 2$, $\tilde\theta_j \le \frac14$ for all $j < k$ ($c_2 - 4j \ge 6$), so the condition is carried to
$\Psi_{\hat\theta}(\hat v) \in Z(\hat\theta)$ at the end of the block, $\hat\theta = 2/(4 + \vartheta'')$, read in the same
$s_1 = s/\zeta$. By the proof of (T) the starts with $s_1 < 1 - \frac{\vartheta''}2$ climb, with $\Psi(\hat v) = 2\hat\theta - \hat v$,
$\hat v = 1 - \hat\theta + \hat\theta s_1$; and $2\hat\theta - \hat v > 1 - 2\hat\theta$ if and only if $s_1 < 5 - 2/\hat\theta = 1 -
\vartheta''$.
\end{proof}

For $\rho = 3$ this fails: every launch in $(0, (1 - \vartheta'')\zeta/2)$ climbs (Proposition~\ref{prop:renorm}(T)), and the
computation of (iii) (every $\tilde\theta_j \le \frac14$, as $c_2 - 4j \ge 7$), now at $\hat\theta = 2/(5 + \vartheta'') \le
\frac25$, gives $\Psi(\hat v) < 3\hat\theta - 1 \le 1 - 2\hat\theta$: none of these first climbs is an over-step, and
Lemma~\ref{lem:climbs} has no analogue. What excludes an in-range finite point is the parity of the denominator: a finite point
has $4 \mid q$ (\cite[Theorem~1]{TGI}), and then the walk of Proposition~\ref{prop:rho3} has odd period.

\begin{proposition}\label{prop:rho3}
Let $\frac14 < G < \frac13$ be rational, with $\vartheta = [0; 1, c_2 + \vartheta'']$ and $c_2 \equiv 3 \pmod 4$. Then $G$ is
not a finite point of $T_G$. If its denominator is even, an open set of launches in $((1 - \vartheta'')\zeta/2, \zeta)$
neither closes nor leaves the first pair of levels.
\end{proposition}

\begin{proof}
Write $\vartheta'' = a/b$ in lowest terms ($a = 0$, $b = 1$ if $\vartheta'' = 0$).

\emph{The walk.} By the proof of (T), the block ends at $\mathsf L^*(\hat\theta)$, $\hat\theta = 2/(5 + \vartheta'') \in
(\frac13, \frac25]$, read in $s_1 = s/\zeta$, and the starts with $s_1 > \frac{1 - \vartheta''}2$ are the starts of $[2\hat\theta,
1)$. Lemma~\ref{lem:chain}(R2) carries them onto $\mathsf L^*(\hat\theta')$, $\hat\theta' = 2/(1 + \vartheta'') \ge 1$, in which
no start is labelled climb, $W(\hat\theta')$ being empty up to a point. So a launch of $((1 - \vartheta'')\zeta/2, \zeta)$ never
climbs, and it closes if and only if the walk of $A(\hat\theta') = A(\omega)$, $\omega := \{\hat\theta'\}$, from its start returns;
otherwise it neither closes nor leaves the first pair (Lemma~\ref{lem:leg}). Now $\omega \equiv 2b/(a + b) \pmod 1$ and
$\gcd(2b, a + b) = \gcd(2, a + b)$, so $\omega$ has denominator $M = a + b$ if $a + b$ is odd and $M = (a + b)/2$ if $a + b$ is
even; thus $M$ is odd if and only if $a + b \not\equiv 0 \pmod 4$.

\emph{Period sums.} Read the walk on $\R/2\Z$ by $Y = 2u$: the rotation $R(Y) = Y + 2\omega$ of Lemma~I.4.8 (its $\beta$ is $2\omega$), of period $M$, $\varkappa = 2/M$, with $d := f$,
i.e.\ $d = -1$ on $(0, 1]$ and $+1$ on $(1, 2]$ (the half-open ends play no role off a countable set). An Aaronson--Keane start
$u_0$ has $f(u_0) = 1$, so $Y_0 := 2(u_0 + \omega)$ is a start in the sense of Lemma~I.4.8, and $S_n(u_0) = 1 + V_{n-1}(Y_0)$.
If $M$ is even, the ends $0, 1, 2$ lie in $\varkappa\Z$, so the period sum of Lemma~I.4.8(iii) vanishes identically, and by (i)
$V_{M-1}(Y_0) = -1$: every start returns, and every launch of the piece folds. If $M$ is odd, $1 = (\frac{M - 1}2 + \frac12)\varkappa$
lies in the shifted coset, so that period sum is $1$ on an open set, and Lemma~I.4.8(ii) gives an open interval of starts $Y$
with $V_j(Y) \ge 0$ for all $j$; for these $u_0 := Y/2 - \omega$ has $f(u_0) = 1$ and $S_n(u_0) \ge 1$ for all $n \ge 1$, so
$\tau = \infty$: an open set of launches of the piece neither closes nor leaves the first pair.

\emph{Parity.} Let $G = r/q$ in lowest terms. Then $\vartheta = (2q - 4r)/q$, and also $\vartheta = N/D$ with $N := c_2b + a$, $D :=
N + b$, coprime as $\gcd(N, b) = \gcd(a, b) = 1$ (below, each expression of $\vartheta$ is in lowest terms: $\gcd(2q - 4r, q) = 1$
for odd $q$, $\gcd(2(\hat q - r), \hat q) = 1$ for odd $\hat q$, $\gcd(\hat q - r, \hat q/2) = 1$ for even $\hat q$, as $\gcd(r, q) = 1$); and $a + b = N - (c_2 - 1)b \equiv N - 2b \pmod 4$. If $q$ is odd, $G$ is not a
finite point by Lemma~I.4.3. (Then $N = 2q - 4r \equiv 2$ and $b = q - N$ is odd, so $a + b \equiv 0 \pmod 4$ and the
piece folds completely.) If $q = 2\hat q$, then $r$ is odd and $\vartheta = 2(\hat q - r)/\hat q$. For odd $\hat q$, $N = 2(\hat q - r) \equiv 0 \pmod 4$ and $b
= \hat q - N$ is odd, so $a + b \equiv 2 \pmod 4$; for even $\hat q$, $N = \hat q - r$ is odd, and so is $a + b$. In both cases an open set of
launches never closes, and $G$ is not a finite point.
\end{proof}

\emph{The mechanism.} A launch that climbs does so from its landing after one excursion in the first pair, at $\Psi_\theta$ of its
start, and the step after the climb is an over-step exactly when that landing lies below $2 - 2\theta$
(Lemma~\ref{lem:overstep}): for $G \ge \frac13$ always, and for $G < \frac13$ exactly when, read at $\tilde\theta = 1 - \theta$, it
lies in the zone $Z(\tilde\theta)$, the strip of width $\tilde\theta$ just below the edge $1 - \tilde\theta$ of the window. The rule
(R2) carries this zone down the chain while the rotation number is at most $\frac14$, and at the last step turns it into the
window itself (Lemma~\ref{lem:zone}); so a first climb is an over-step exactly when the corresponding start at the end of the
block climbs, and for $c_2 \equiv 0, 1, 2 \pmod 4$ this yields a set of positive measure of over-step climbs
(Lemma~\ref{lem:climbs}). For $c_2 \equiv 3$ the block ends at a rotation number in $(\frac13, \frac25]$, where the climbing launches
land below the zone, so their climbs are in range; what remains is arithmetic: a finite point has $4 \mid q$, and that makes
the walk of Proposition~\ref{prop:rho3} of odd period, which leaves an open set of launches that never close.

\begin{table}[htbp]
\centering\small
\begin{tabular}{p{0.30\textwidth}p{0.38\textwidth}p{0.24\textwidth}}
case & what it gives & by \\ \hline
$G \ge \frac13$ & every first climb is an over-step, so no cell climbs; all cells stay, and $\vartheta \in \CF$ & Lemmas~\ref{lem:overstep}, \ref{thm:class} \\[2pt]
\multicolumn{3}{l}{$G < \frac13$, $\vartheta \notin \CF$:} \\
\quad renormalization never stops & infinitely many cells & proof of Lemma~\ref{thm:class} \\
\quad stop of type (b), any level $k$ & launches of positive measure that never close & proof of Lemma~\ref{thm:class} \\
\quad stop of type (a1) or (a2) at $k \ge 1$ & climbing launches of positive measure, first climbs over-steps (level $0$ has $\rho = 0$, $\vartheta'' > 0$) & (T), (S)$^k$, Lemma~\ref{lem:climbs}(i) \\
\quad $k = 0$, (a1): $\rho = 1$, $\vartheta'' > 0$ & over-step climbs on $((1 - \vartheta'')\zeta, \zeta)$ & Lemma~\ref{lem:climbs}(ii) \\
\quad $k = 0$, (a2): $\rho = 2$ & over-step climbs on $(0, (1 - \vartheta'')\zeta)$ & Lemma~\ref{lem:climbs}(iii) \\
\quad $k = 0$, (a2): $\rho = 3$ & $G$ rational, and not a finite point & Theorem~I.4.6, Proposition~\ref{prop:rho3}
\end{tabular}
\caption{The cases of the proof of Theorem~\ref{thm:C}, ``only if''. The stop types are those of the proof of
Lemma~\ref{thm:class}. Each case contradicts finiteness with all cells in range; only $\rho = 3$ at level $0$ needs the
arithmetic of $G$.}
\label{tab:Ccases}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
Table~\ref{tab:Ccases} sorts the cases.
If $\vartheta \in \CF$, Lemma~\ref{thm:class} gives the cells, all staying and in range. Conversely, let $G$ be a finite point all of whose cells are in range. All but finitely many launches lie in cells,
and no cell has an over-step, so only finitely many launches have a first climb that is an over-step. If $G \ge \frac13$, then
by Lemma~\ref{lem:overstep} every first climb is an over-step, so only finitely many launches climb and no cell climbs; every
cell stays and $\vartheta \in \CF$ by Lemma~\ref{thm:class}. Let $G <
\frac13$ and suppose $\vartheta \notin \CF$. As in the proof of Lemma~\ref{thm:class}, if the renormalization never stops,
$G$ has infinitely many cells; otherwise it stops at a level $k$, $\vartheta_k = [0; c, c' + t_k]$, of type (a1), (a2) or (b),
and a stop of type (b) gives a set of positive measure of launches that never close. Neither is possible at a finite point.
If $k \ge 1$, level $0$ has $\rho = 0$ and $\vartheta'' > 0$, and the interval of climbing launches that (T) gives at level
$k$ maps, by (S) applied $k$ times, to a set of positive measure of launches of $G$ that climb; by
Lemma~\ref{lem:climbs}(i) their first climbs are over-steps. If $k = 0$, type (a1) is $\rho = 1$ with $\vartheta'' > 0$, and
type (a2) is $\rho = 2$ or $\rho = 3$. For $\rho = 1, 2$, Lemma~\ref{lem:climbs}(ii), (iii) give an interval of launches whose
first climbs are over-steps. For $\rho = 3$, $G$ is rational by Theorem~I.4.6, and
Proposition~\ref{prop:rho3} says that $G$ is not a finite point.
\end{proof}

At odd denominator the proof of Proposition~\ref{prop:rho3} shows more: every launch in $((1 - \vartheta'')\zeta/2, \zeta)$
folds, so every lattice interval of Lemma~I.4.3 that never closes lies among the launches of $(0, (1 -
\vartheta'')\zeta/2)$, whose first climbs are not over-steps.


\section*{Use of AI}
This paper --- its text and its proofs --- was drafted by an AI system (Claude, Anthropic) working under the author's
direction, and checked by independent AI review passes. The author takes responsibility for its content.

\end{document}